%% file: main.tex
\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{graphicx,fancyvrb}

\usepackage{hyperref}
\DeclareRobustCommand{\AuthorName}{\texorpdfstring{\includegraphics[height=9pt]{author-name.pdf}}{}}

\hypersetup{hidelinks,pdftitle={Fuglede's conjecture in cyclic groups of order p squared q squared r squared},pdfauthor={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\low}{\operatorname{low}}
\newcommand{\topd}{\operatorname{top}}

\title[Fuglede's conjecture for three prime squares]{Fuglede's conjecture in cyclic groups of order \(p^2q^2r^2\)}
\author{\AuthorName}
\date{December 2026}
\begin{document}
\begin{abstract}
We prove that every nonempty spectral subset of the cyclic group of order \(p^2q^2r^2\), with \(p,q,r\) pairwise distinct primes, tiles the group by translations. There is no size condition on the subset or restriction on the relative sizes of the primes; the result includes the prime \(2\). The proof uses exact reductions of spectral pairs in prime-power coordinates, together with orthogonal projections associated with actual Fourier rows, cyclotomic coefficient separation, and explicit common-complement lifts. Together with the known tiling-to-spectral implication this establishes Fuglede's conjecture on these cyclic groups. A companion Lean~4 development verifies the unconditional equivalence for the actual finite Fourier characters and unique translational decompositions.
\end{abstract}
\maketitle
\input{sections/01-introduction}

\input{sections/02-preliminaries}

\input{sections/03-reductions}

\input{sections/04-branch-assembly}
\input{sections/05-singleton-low-support}
\input{sections/06-both-full}
\input{sections/07-one-full}
\input{sections/08-residual-grid}
\input{sections/09-peeled}
\input{sections/10-endpoints}
\input{sections/10-formalization}
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}

%% file: sections/01-introduction.tex
\section{Introduction}
Fuglede's conjecture identifies two a priori different notions of a set: translational tiling and the existence of an orthogonal basis of characters. In a finite cyclic group both are exact finite conditions. Although this setting eliminates analytic limiting issues, the spectral condition still involves zeros of a Fourier mask at all differences of a second set of the same size. A tiling, on the other hand, requires a complement that works simultaneously at every group element.

For \(N\geq 1\), write \(C_N=\Z/N\Z\) and let
\[
 \chi_y(x)=\exp(2\pi ixy/N),\qquad x,y\in C_N .
\]
A nonempty set \(A\subset C_N\) is \emph{spectral} if there is a set \(B\subset C_N\) with \(\abs A=\abs B\) such that the restrictions of the characters \(\chi_y\), \(y\in B\), form an orthogonal basis of \(\C^A\). We call \((A,B)\) a spectral pair. A set \(A\) \emph{tiles} \(C_N\) if \(A+T=C_N\) with unique representations for some \(T\subset C_N\); we write \(A\oplus T=C_N\).

\begin{theorem}\label{thm:main}
Let \(p,q,r\) be distinct primes. For every nonempty subset \(A\subset C_{p^2q^2r^2}\), the following are equivalent:
\begin{enumerate}
\item \(A\) is spectral in \(C_{p^2q^2r^2}\).
\item \(A\) tiles \(C_{p^2q^2r^2}\) by translations.
\end{enumerate}
\end{theorem}

The principal assertion is the implication from spectrality to tiling. The proof actually gives tilings for both members of an arbitrary spectral pair. In particular, the argument does not assume in advance that the common cardinality divides the ambient group order. All occurrences of this divisibility are consequences of the proof or of an explicitly constructed tiling.

Coven and Meyerowitz \cite{CovenMeyerowitz} introduced conditions \((T1)\) and \((T2)\) on cyclotomic divisors of a mask polynomial. They proved their sufficiency and proved necessity in the two-prime cardinality setting. The spectral construction associated with these conditions is due to {\L}aba \cite{Laba}. Necessary \((T2)\) for integer tilings of period \((pqr)^2\) was established by {\L}aba and Londner \cite{LabaLondnerOdd,LabaLondnerEven}; the reverse implication of Theorem~\ref{thm:main} therefore follows from existing results. A more recent general CRT/digit proof of tiling necessity is given by Li et al.\ \cite{LiCRT}, and the companion formal development proves the needed implication along that route. We separate the two directions, rather than presuppose any spectral necessity of the CM conditions.

For context, the two-prime arbitrary-exponent theorem is given by Song and Wang \cite{SongWang}. We also use a smaller cyclic-group endpoint, order \(P^2Q^2R\) with distinct primes in any placement, as in \cite{SmallPack}; the application always takes a genuine ordinary spectral pair in the smaller group. In particular a weighted projection with the correct rank is not silently substituted for such a pair.

\subsection*{Proof architecture}
After applying the Chinese remainder isomorphism, work with the product
\[
 G=C_{p^2}\times C_{q^2}\times C_{r^2}.
\]
The lowest native digits determine the coarse cells; within each such cell the remaining native digits are prime-order coordinates. The proof proceeds by the following branching rule:
\begin{enumerate}
\item A missing lowest label on either shore gives a true same-cardinality reflected digit deletion, with a lift of the original complement.
\item If both shores have all lowest labels, their comparisons of full order \(p^2q^2r^2\) divide the argument into three branches: neither shore, both shores, or just one shore has such a comparison.
\item In the first branch a finite coordinate-intersection argument makes both lowest supports full stars, and native mixed moments rule out a genuine pair.
\item In the other two branches, primitive relative moments on actual lowest cells give literal lines, actual no-line remainders, or positive-center configurations. Full lines are removed or folded with verified carry conditions. For the residuals, instead of passing to a hypothetical basis of a projected space, we use orthogonal projections onto the \emph{actual} source columns. Their constant-block and mode-by-mode identities constrain the observed geometries and give explicit complements.
\end{enumerate}
Several of the projection, cyclotomic, and digit-deletion lemmas continue to make sense at arbitrary prime-power exponents. The closure of this paper is nevertheless proved for exactly \((2,2,2)\); in particular the availability of a lemma at higher exponents does not establish its hypotheses for every higher-exponent pair.

The formal companion verifies Theorem~\ref{thm:main} in the literal cyclic-group formulation, rather than an abstract conditional collection of reduction interfaces. We record the correspondence between the paper and the actual final theorem in Section~\ref{sec:lean}.

%% file: sections/02-preliminaries.tex
\section{Fourier notation and exact cyclotomic separation}\label{sec:notation}

\subsection{Spectral pairs and comparison orders}
For a finite subset \(A\) of a finite abelian group with the chosen duality, write
\[
 \widehat{1_A}(\xi)=\sum_{a\in A}\chi_\xi(a).
\]
For an ordinary spectral pair \((A,B)\) of common cardinality \(n>0\), the matrix
\[
 U_{a,b}=\frac{1}{\sqrt n}\chi_b(a)
\]
is square and unitary. In particular
\begin{equation}\label{eq:spectralpair}
 \widehat{1_A}(b-b')=0\quad(b\ne b'),\qquad
 \widehat{1_B}(a-a')=0\quad(a\ne a').
\end{equation}
Translations of either member preserve spectrality. Equation~\eqref{eq:spectralpair} is symmetric in the two shores.

If \(A\subset C_N\), set \(A(X)=\sum_{a\in A}X^{\widetilde a}\), where \(\widetilde a\in\{0,\ldots,N-1\}\) is its integer representative. If a difference has order \(d>1\), its Fourier value is an evaluation of \(A(X)\) at a primitive \(d\)-th root of unity. Because \(A(X)\) has integer coefficients, vanishing is equivalent to \(\Phi_d\mid A(X)\), where \(\Phi_d\) is the \(d\)-th cyclotomic polynomial. Thus the zero condition depends only on the order of the difference, not the choice of primitive root.

On \(G=C_{p^2}\times C_{q^2}\times C_{r^2}\) use the pairing
\[
 \chi_y(x)=\prod_{s\in\{p,q,r\}}\exp(2\pi i x_sy_s/s^2).
\]
The point-side CRT isomorphism is the usual reduction modulo each square. The frequency-side map is the induced dual isomorphism: its coordinate at \(s^2\) is the reduction multiplied by the inverse of \(N/s^2\) modulo \(s^2\), where \(N=p^2q^2r^2\). Indeed the idempotent giving the \(s\)-CRT coordinate is \((N/s^2)(N/s^2)^{-1}_{s^2}\), and the cyclic character decomposes into the product of these three characters. Hence spectrality and tiling transport exactly between the cyclic and product formulations.

For a coordinate \(x_s\in C_{s^2}\) write its representative as
\[
 x_s=x_{s,0}+s x_{s,1}, \qquad 0\leq x_{s,0},x_{s,1}<s.
\]
The two digits are the \emph{lowest} (\(\low_s\)) and \emph{top} (\(\topd_s\)) digit. A \emph{cell} is the actual subset of a shore with a fixed triple of lowest digits. A \emph{full top \(s\)-line} is the set of all \(s\) top tags at fixed other exact coordinates and fixed lowest \(s\)-digit. The \(s\)-order of a nonzero comparison is \(s^2\) when its lowest digits differ and \(s\) when the lowest digits agree and the top digits differ. The \(s\)-order of a zero comparison is \(1\). A comparison is \emph{full primitive} if the lowest digits differ on all three axes; a nonzero \emph{pure top} comparison has order one prime only.

\subsection{Relative coefficients}
For coprime positive integers \(s^a,h\), with \(s\) prime, the standard cyclotomic-field degree calculation gives
\[
 [\Q(\zeta_{s^a},\zeta_h):\Q(\zeta_s,\zeta_h)]=s^{a-1}.
\]
Consequently the powers \(1,\zeta_{s^a},\ldots,\zeta_{s^a}^{s^{a-1}-1}\) form a basis over \(\Q(\zeta_s,\zeta_h)\). This remains true with \(\zeta_{s^a}\) replaced by any primitive root. When \(a\geq2\), one can also isolate the first source digit over \(\Q(\zeta_{s^{a-1}},\zeta_h)\).

\begin{lemma}[Primitive coefficient separation]\label{lem:coeff}
Let \(K\) be generated over \(\Q\) by roots of unity of orders coprime to a prime \(s\). If
\[
 \sum_{t=0}^{s-1}c_t\zeta_s^{ut}=0,\quad c_t\in K,\quad u\not\equiv0\pmod{s},
\]
then \(c_0=\cdots=c_{s-1}\). At a primitive order \(s^a\), \(a\geq2\), the analogous equality over \(K\) implies the equality of the top-child coefficients separately in each fixed residue modulo \(s^{a-1}\).
\end{lemma}
\begin{proof}
The minimal polynomial of \(\zeta_s^u\) over \(K\) is \(1+T+\cdots+T^{s-1}\). For the second assertion, first write each exponent \(v+s^{a-1}t\), \(0\le v<s^{a-1}\), and use the relative basis just described. Apply the first assertion in each coefficient.
\end{proof}

For a full primitive comparison on one shore of a pair in \(G\), the independent relative bases over \(\Q(\zeta_p,\zeta_q,\zeta_r)\) isolate the opposite shore's actual lowest triples. Each actual cell then has zero primitive \(pqr\) moment; this is a zero of the literal top-tag array of the cell, not a weighted sum across cells. We will use the same argument with two active primaries, with the remaining coordinate phase in the coefficient field. Coprimality of the primary conductors also gives independent Galois conjugation in these coordinates.

\begin{lemma}[Short positive sums]\label{lem:short}
Let \(s_1,\ldots,s_k\) be distinct primes, and let \(L\) be a product of powers of these primes. A nonempty multiset of \(m<\min s_i\) roots of unity of orders dividing \(L\) has nonzero sum.
\end{lemma}
\begin{proof}
Write the roots as products of their prime-primary coordinates using coprimality. For one prime with an active conductor, separate lower prefixes by the relative basis and then apply Lemma~\ref{lem:coeff}. In any occupied parent the number of occupied prime children is at most \(m<s_i\); a missing coefficient forces all its child contributions to vanish separately. Retain a nonempty child and remove the common phase. Repeating for all prime-primary coordinates reduces a putative zero to a nonempty positive integer sum, which is impossible.
\end{proof}

\subsection{Actual projections}
For a set \(H\subset B\) in a spectral pair, let \(Q_H=U P_H U^*\) be the orthogonal projection on the actual normalized Fourier columns indexed by \(H\). The entries are
\[
 (Q_H)_{a,a'}=\frac1n\sum_{b\in H}\chi_b(a-a').
\]
For a partition \(B=\bigsqcup H_\nu\), the projections \(Q_{H_\nu}\) are mutually orthogonal and sum to the identity. Their restrictions to a specified actual row subspace are positive compressions; they need not be projections unless the subspace reduces the corresponding operator. We repeatedly use these facts, along with the identities
\[
 Q^2=Q,\quad Q_HQ_{H'}=0\ (H\cap H'=\varnothing),\quad
 \tr(Q_H)=|H|.
\]
In particular every formula involving a projected block will specify whether it is a positive compression or a true projection.

\begin{lemma}[Prime Fourier minors]\label{lem:cheb}
The matrix \((\zeta_s^{uv})_{u\in I,v\in J}\) for \(s\) prime and distinct native labels \(I,J\subset C_s\) has rank \(\min(|I|,|J|)\) over \(\C\).
\end{lemma}
\begin{proof}
This is the prime Fourier minor theorem (Chebotarev's theorem); see, for example, \cite{TaoPrime}. Equivalently all square minors of the prime Fourier matrix are nonzero. We use it over the complex field only, not after reducing in an alien characteristic.
\end{proof}

\subsection{CM profiles and the tiling-to-spectral direction}
For a nonempty \(A\subset C_N\), let \(\mathcal S_s(A)\) denote the set of positive exponents \(d\) with \(s^d\mid N\) and \(\Phi_{s^d}\mid A(X)\), for each prime \(s\mid N\). The finite forms of the Coven--Meyerowitz conditions are
\begin{align}
 (T1)\quad & |A|=\prod_{s\mid N}s^{|\mathcal S_s(A)|},\\
 (T2)\quad & \Phi_{\prod_{s\in I}s^{d_s}}\mid A(X)
  \quad\text{for every nonempty }I\subset\{s:s\mid N\},\quad
  d_s\in\mathcal S_s(A).
\end{align}
The usual pure-profile bound follows from monic cyclotomic divisibility: for any \(A\), \(s^{|\mathcal S_s(A)|}\) divides \(|A|\), since the distinct monic factors have values \(s\) at 1. In particular the count of genuine pure orders is at most the corresponding valuation of the actual cardinality.

\begin{lemma}[The canonical spectrum]\label{lem:canonical-spectrum}
If \(A\subset\prod_s C_{s^{a_s}}\) satisfies \((T1)\) and \((T2)\), it has an ordinary spectrum.
\end{lemma}
\begin{proof}
In each frequency coordinate, put a free native digit at position \(a_s-d\) for each \(d\in\mathcal S_s(A)\) (position zero is the lowest), and fix all other frequency digits at zero. The Cartesian product of these frequency sets has cardinality \(|A|\) by \((T1)\). If two of its elements differ, the first differing frequency digit in every changing coordinate is one of the prescribed free digits; its conductor is the corresponding \(s^d\). By \((T2)\) their entire mixed comparison is a zero of \(A\). The resulting square character matrix is orthogonal, hence this is an actual spectrum.
\end{proof}

For \(N=p^2q^2r^2\), every translational tile satisfies \((T1)\) and \((T2)\) by \cite{CovenMeyerowitz,LabaLondnerOdd,LabaLondnerEven}. Lemma~\ref{lem:canonical-spectrum} proves the reverse implication in Theorem~\ref{thm:main}. The formal development uses the more general CRT reduction for tiles of \cite{LiCRT} followed by exactly this pure-profile spectrum construction; it does not introduce a tiling-to-spectral axiom. The rest of the paper establishes the spectral-to-tiling implication.

%% file: sections/03-reductions.tex
\section{True digit reductions and complement lifts}\label{sec:reductions}
We now record two operations used in the proof. Their important feature is that they preserve an \emph{ordinary} smaller spectral pair. A weighted conditional Gram is not itself a spectrum.

Write \(G=C_{t^2}\times H\), where \(t\) is one of the three primes and \(H\) is the product of the two other prime-square factors. Let \((X,Y)\) be a nonempty true spectral pair. For \(x=(x_0+t x_1,x_H)\) and \(y=(y_0+t y_1,y_H)\) use the literal digits \(0\leq x_0,x_1,y_0,y_1<t\).

\begin{proposition}[Missing lowest digit]\label{prop:missing}
If the actual lowest \(t\)-digit support of \(Y\) is proper, define
\[
 \bar X=\{(x_0,x_H):x\in X\},\quad
 \bar Y_{\sigma}=\{(y_1+\sigma(y_0),y_H):y\in Y\}
 \subset C_t\times H
\]
for an arbitrary function \(\sigma:C_t\to C_t\). Then both maps are injective on their original sets and \((\bar X,\bar Y_{\sigma})\) is a true ordinary spectral pair for every \(\sigma\).
\end{proposition}
\begin{proof}
Take two distinct indexed original data rows \(x,x'\), and write \(d_H=x_H-x_H'\). If \(x_0\ne x_0'\), their old \(t\)-comparison has order \(t^2\). The relative degree-\(t\) basis over the field generated by \(\zeta_t\) and the \(H\)-roots isolates the sum over each literal old \(y_0\). After stripping its common phase, the individual sums of \(\zeta_t^{(x_0-x_0')y_1}\chi_{y_H}(d_H)\) vanish. The shift by \(\sigma(y_0)\) just multiplies each of these zero sums by a unit. If \(x_0=x_0'\) and \(x_1\ne x_1'\), the old \(t\)-comparison has order \(t\); the coefficient at a missing \(y_0\) is zero. Lemma~\ref{lem:coeff} forces every other coefficient to be zero too, so the compressed moment (the sum of those coefficients) vanishes. If the two \(t\)-coordinates agree, the comparison is unchanged. Thus the square indexed Fourier table after both projections has mutually orthogonal rows of squared norm \(n\). Repeated projected rows or columns would contradict its invertibility. This gives actual injectivity and a true smaller pair, including when \(t=2\).
\end{proof}

\begin{lemma}[Carry for a missing-digit reduction]\label{lem:carry}
In Proposition~\ref{prop:missing}, suppose \(\bar X\) tiles and there is a common complement \(T\subset C_t\times H\) tiling \emph{every} \(\bar Y_\sigma\). Then both \(X\) and \(Y\) tile \(G\).
\end{lemma}
\begin{proof}
The actual projection \(X\to\bar X\) is injective and is a homomorphic quotient on the ambient groups. The full inverse image of a complement of \(\bar X\) therefore tiles \(G\) with \(X\): given a target, its quotient chooses a unique actual \(x\) and reduced complement element, and the kernel digit is uniquely corrected.

For \(Y\) use the proposed complement
\[
  \{(d+t t_1,h):(t_1,h)\in T,\quad 0\le d<t\}.
\]
Fix an actual target \(w=(w_0+t w_1,w_H)\). For a summand \(y\), the lowest complement digit is forced to be the representative of \(w_0-y_0\) modulo \(t\). The carry from adding the two lowest digits is \(c_w(y_0)=1_{\{y_0>w_0\}}\). The remaining equations are precisely the reduced factorization of \((w_1,w_H)\) by \(\bar Y_{c_w}\oplus T\). Both the reduced complement and the actual summand are unique, because the projection to \(\bar Y_{c_w}\) is injective. Thus the proposed complement works for every target.
\end{proof}

When \(t=2\) and one lowest digit is missing, translation puts \(Y\) in the subgroup of coordinates with lowest digit zero. The smaller map on \(Y\) is then an actual group isomorphism of that subgroup followed by the unchanged horizontal coordinates. A lower complement lifts to that subgroup, then extends by a set of coset representatives. No same-spectrum common-complement hypothesis across different shifts is needed in this unary case.

\begin{proposition}[Full literal top period]\label{prop:period}
Suppose \(X\) is a disjoint union of full literal top \(t\)-lines. Put \(\bar X=\{(x_0,x_H):x\in X\}\). For each native \(s\in C_t\), put \(Y_s=\{y\in Y:y_0=s\}\) and \(\bar Y_s=\{(y_1,y_H):y\in Y_s\}\). Then every \(Y_s\) has \(n/t\) points and each \((\bar X,\bar Y_s)\) is a true ordinary spectral pair. If \(\bar X\) tiles and the sets \(\bar Y_s\) admit a common complement, then both original shores tile.
\end{proposition}
\begin{proof}
Apply the unitary \(t\)-point Fourier transform separately to each actual full top line in \(X\). A column from \(Y_s\) has nonzero entries only in the single native mode indexed by \(s\) on each line. The resulting \(t\) mode spaces each have dimension \(n/t\), and the unitary original column basis fills them. Thus \(|Y_s|=n/t\), and stripping the common row phase from the remaining square matrix yields the stated lower spectral pair. The projection inside each fixed \(s\) is injective. The original \(X\) is the full inverse image of \(\bar X\), so a complement of \(\bar X\) lifts by any set of representatives. If \(T\) is a common complement of the \(\bar Y_s\), the lift \(\{(t t_1,h):(t_1,h)\in T\}\) tiles with \(Y\): the target lowest digit selects exactly one slot \(Y_s\), and the remaining coordinates have the unique lower decomposition in that slot.
\end{proof}

Both propositions are exact reductions of the two original sets; the required common-complement information cannot be deduced solely from the existence of individual lower tilings. We supply that information in the smaller-order and common-spectrum results below.

%% file: sections/04-branch-assembly.tex
\section{Smaller-order endpoints and structure of the argument}\label{sec:endpoints}
The reductions in Section~\ref{sec:reductions} land in the group
\[
 H_{u,v;t}=C_{u^2}\times C_{v^2}\times C_t,
\]
where \(u,v,t\) are pairwise distinct primes. We distinguish a common-complement assertion from the individual assertion that every spectral set tiles.

\begin{lemma}[Prime-power coindex]\label{lem:coindex}
Let \(G=C_{s^a}\times H\), where \(H\) is cyclic and \(s\nmid |H|\). Suppose \((X,Y)\) is an ordinary spectral pair of size \(n\), and \(|H|\mid n\). Both shores tile, satisfy the CM conditions, and their pure \(s\)-profiles are reflected: the order \(s^d\) on one shore is marked exactly when the order \(s^{a+1-d}\) on the other is marked.
\end{lemma}
\begin{proof}
Set \(f=v_s(n)\). In the fibre \(X_h=\{x_s:(x_s,h)\in X\}\), the first differing digit of any pair gives a pure zero of \(Y\). There are at most \(f\) such pure marked orders, by the pure-profile bound in Section~\ref{sec:notation}. Thus the native \(s\)-ary tree of every such fibre can branch at at most \(f\) fixed depths, each with at most \(s\) children. It has at most \(s^f\) leaves. As \(|H|s^f\mid n\) and \(n\le |H|s^f\), equality holds, every fibre is nonempty, and each tree has full branching at precisely those \(f\) allowed depths and single continuation otherwise. In particular its descendant counts at every branching node are equal among the children. The same statements hold after exchanging \(X,Y\).

In the fibre of \(X\), balanced children at a branching depth \(d-1\) give a pure zero of order \(s^d\) by relative cyclotomic separation. Conversely the set of those depths is reflected from the pure orders of \(Y\). Thus all \(s\)-profiles exhaust their budgets and reflect. The zeros in question hold within each actual fibre, and therefore also when multiplied by any \(H\)-character and summed over \(h\). The marginal over \(H\) is constant, so all nontrivial \(H\)-characters vanish as well. This gives CM on each shore. For an explicit complement to \(X\), fix zero \(H\)-coordinate and let the \(s\)-coordinate run over the native digit box whose free digits occur at precisely the nonbranching depths of the fibres. A nonzero difference of two distinct complement points cannot equal the difference of two points of \(X\): it would force equal \(H\)-coordinates and a first differing digit at a forbidden depth. The complement size is \(s^{a-f}\); cardinality therefore forces a unique tiling of the entire group. The other shore is symmetric.
\end{proof}

\subsection{The odd-singleton endpoint}
For a nonempty fixed spectrum \(S\subset H_{u,v;t}\), the assertion needed is
\begin{equation}\label{eq:common-odd}
 \exists D\subset H_{u,v;t}\quad
 \forall Z\subset H_{u,v;t},\qquad
 (S,Z)\text{ spectral pair}\ \Longrightarrow\ Z\oplus D=H_{u,v;t}.
\end{equation}
The fixed spectrum itself tiles by the smaller-order theorem. In the all-odd case the common-complement statement is supplied by the singleton specialization of Uyar's Theorem~C \cite{Uyar}. More exactly, its two squared primes can be ordered \(P,Q\) so that \(P\) is odd and the hypotheses read
\[
 (Q\ne2\Rightarrow \gcd(2,t)Q<P),\qquad
 (Q=2\Rightarrow 4<P).
\]
Thus for odd \(t\) it applies to both squared primes odd by taking \(P=\max(u,v)\), and to a squared binary axis whenever the other squared prime exceeds \(4\). The remaining placement is \(\{u,v\}=\{2,3\}\), with odd \(t\ge5\). It needs a separate common-complement argument, not a general invocation of the fact that both smaller shores tile. This argument, together with the binary-singleton endpoint below, is recorded with the explicit common-profile proofs in Section~\ref{sec:common-endpoints}.

\subsection{The binary-singleton endpoint}
For \(t=2\), the preceding Uyar condition need not hold; in particular when \(\max(u,v)\le 2\min(u,v)\) it cannot be used. The actual endpoint is the common-complement assertion in \eqref{eq:common-odd} for \(H_{u,v;2}\), proved by the binary common-profile and horizontal-layer argument in Section~\ref{sec:common-endpoints}. A missing-digit reduction only needs ordinary tiling in this binary case, but a full period reduction must use the genuine common complement. The two uses are distinguished in the formal proof.

\subsection{Assembly of the three comparison branches}
Take an arbitrary true nonempty pair \((X,Y)\) in the three-square group. If a lowest label is missing on either shore, rename it as source and apply Proposition~\ref{prop:missing}, with Lemma~\ref{lem:carry} and the corresponding common-complement endpoint. The shifted reduced sets all share the fixed smaller opposite shore. In the binary unary case the subgroup lift described after Lemma~\ref{lem:carry} also suffices.

Henceforth assume full lowest marginals on both shores. Section~\ref{sec:stars} excludes the possibility that neither shore has an actual comparison of full order. There remain two branches.

\begin{enumerate}
\item Both shores have a full comparison. The true relative-basis zeros in each actual retained cube, line absorption, and the mixed-direction comparison analysis yield either a whole literal period, a coindex endpoint, or direct tiling. These are treated in Section~\ref{sec:bothfull}.
\item Exactly one shore has a full comparison. The other has the star support described in Lemma~\ref{lem:starclassification}. The full-comparison shore either has a pure top comparison, or not. The former yields an endpoint by the actual arm and centre analysis of Section~\ref{sec:onefull}. If there is no pure top comparison, the centreless case is also disposed of there. When the centre is present, peel all available complete native top lines; a nonempty residual is handled in Section~\ref{sec:residual}, and the entirely peeled centre in Section~\ref{sec:peeled}.
\end{enumerate}

The conclusions of the branches concern the original shores. In particular an isolated smaller spectral pair is not counted as a reduction unless the required lifting or a direct complement for the original set has been supplied. This is the comparison tree of the formalized proof; the exact Lean declarations are identified in the final section.

%% file: sections/05-singleton-low-support.tex
\section{The branch with no full comparison on either side}\label{sec:stars}
A full comparison is a difference of order \(p^2q^2r^2\), equivalently a pair whose lowest labels differ on all three axes. We first prove the elementary support classification independently of the Fourier table.

\begin{lemma}[Coordinate-intersecting lowest supports]\label{lem:starclassification}
Let \(S\subset C_p\times C_q\times C_r\) project onto each of its three factors and suppose every two members agree in at least one coordinate. Then, after translation of the three labels, \(S\) is the union of the three noncentral coordinate arms, possibly with the origin.
\end{lemma}
\begin{proof}
If all differences change at most one coordinate, \(S\) lies on one coordinate line (fix any distinct pair; a point off their line would differ from one of them in two coordinates), contrary to full projections. Thus there is a pair changing two coordinates; after renaming coordinates write it as \((a_0,b_0,c_0),(a_1,b_1,c_0)\) with \(a_0\ne a_1,b_0\ne b_1\). Any point with third coordinate different from \(c_0\) must have crossed corner \((a_0,b_1)\) or \((a_1,b_0)\). At least one such point exists. If just one type occurs, say the first, every point on \(c_0\) has first coordinate \(a_0\) or second coordinate \(b_1\); every point off \(c_0\) has the crossed corner. The resulting set lies on the three arms through \((a_0,b_1,c_0)\). Full projections force all noncentral labels on each arm. If both types occur, their third coordinates must coincide, and all off-plane points have this same third coordinate. A point on \(c_0\) must agree with both crossed corners, hence is one of the original two. This configuration uses at most two labels per axis, impossible for three distinct primes with full projections.
\end{proof}

A retained cube is an actual fibre over a lowest triple. Its three varying coordinates are the top digits. A pure top comparison is a difference changing exactly one of these top digits. More generally a cube comparison of type \(I\) changes precisely the axes in \(\varnothing\ne I\subset\{p,q,r\}\).

\begin{lemma}[Star mask]\label{lem:starmask}
Suppose the lowest support of \(Y\) is a full three-arm star. For a cube comparison of type \(I\) on \(X\), every noncentral arm count of \(Y\) on an axis \(t\in I\) is constant, say \(a_t>0\) points per nonzero lowest label, and
\[
 n=\sum_{t\in I}t a_t.
\]
In particular, if a pure top comparison on axis \(t\) occurs, every nontrivial cube comparison on \(X\) changes exactly axis \(t\). If a comparison changing all three axes occurs, no comparison changing a proper nonempty subset occurs.
\end{lemma}
\begin{proof}
Translate the centre on the source to zero. The actual Fourier zero for the cube comparison is
\[
 n+\sum_{t\in I}\sum_{u=1}^{t-1}m_t(u)(\zeta_t^{k_tu}-1)=0,
\]
where \(k_t\ne0\bmod t\) and \(m_t(u)\) is the literal arm count. Independence of the prime cyclotomic fields implies that each separate summand over \(u\) is rational. Since the only rational relation among the \(t\) successive powers of \(\zeta_t\) is their sum, all the \(m_t(u)\) on that axis are equal. Substitution gives the displayed identity. If \(I=\{t\}\) is available, then \(t a_t=n\), excluding any strictly larger type containing \(t\) by positivity. The actual number of points off the noncentral \(t\)-arm is \(n/t\). For a disjoint available type \(J\), its quantity \(\sum_{s\in J} s a_s\) is at most \(\max_{s\ne t}s/(s-1)\) times that number, strictly less than \(n\) (also when \(t=2\)). This contradicts the identity. Finally the identity for all three axes excludes every proper nonempty type by positivity.
\end{proof}

\begin{lemma}[Actual arm-cube marginals]\label{lem:armmarginal}
Suppose both lowest supports are full stars. In every occupied noncentral \(t\)-arm cube of \(Y\), either all top \(t\)-labels occur, or each occupied top \(t\)-slice projects onto all top labels on both other axes.
\end{lemma}
\begin{proof}
Translate the two centres independently to zero. Let \(s\ne t\) be another axis and test the given cube against a comparison of a real \(X_t\)-arm point and a real \(X_s\)-arm point. Both comparison orders on \(t,s\) are full prime squares. Relative cyclotomic separation fixes the actual lowest source labels on those two axes; the noncentral fixed \(t\)-label then confines source points to the chosen arm and automatically fixes the third lowest label. The third-axis comparison has order at most its prime and is therefore constant on this cube. The two full primitive comparisons leave the Fourier coefficient of the actual top \((t,s)\)-marginal with respective nonzero frequencies equal to the two chosen lowest differences (up to a nonzero unit phase). Since all noncentral labels on both data arms exist, every mixed nontrivial coefficient of this integer marginal is zero. Fourier inversion expresses its array as \(A_i+B_j\); the same argument applies with the remaining axis in place of \(s\). If a top \(t\)-label is missing, the corresponding zero row in each array forces all rows constant in the other coordinate. Every occupied row consequently has strictly positive mass at every top label of the other coordinate. This proves the two claimed full projections in each occupied slice.
\end{proof}

\begin{proposition}[Mutual full stars are impossible]\label{prop:mutualstars}
In the three-square group a true spectral pair cannot have full-star lowest supports on both sides, regardless of whether either centre is present.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:starmask} to cube comparisons on \(Y\) with the opposing full-star mask on \(X\). If a pure top comparison occurs on axis \(t\), all nontrivial cube comparisons change precisely that axis. Pick a noncentral cube on another arm \(s\ne t\). Its own top marginal is either complete, producing variation along \(s\), or incomplete, in which case Lemma~\ref{lem:armmarginal} gives variation along both other axes, one distinct from \(t\). Either contradicts the mask.

If a triple comparison occurs, every nontrivial cube pair must differ in every coordinate; hence each cube injects into each top coordinate. The incomplete-own-marginal alternative contradicts this injection, since an occupied slice then contains more than one point. Every noncentral cube has complete own marginal. A cube on the largest-prime arm must then contain at least that prime many points, impossible by injection into a smaller coordinate.

In the remaining case every nontrivial cube pair differs in exactly two coordinates. Let \(L=\max(p,q,r)\), and take a real occupied cube on its arm; call the other primes \(B,C\). If the \(L\) marginal is complete, choose one point for every \(L\)-label. Their \((B,C)\) pairs are distinct and any two agree in exactly one coordinate. Such a family lies on a coordinate line: two different pairs agreeing in the first coordinate preclude any third pair with a different first coordinate, and the reverse statement is symmetric. Its size is at most \(\max(B,C)<L\), a contradiction. If the \(L\) marginal is incomplete, select one occupied \(L\)-slice. It projects onto both \(B,C\). Every pair within this slice differs on both of those axes, so both projections are also injections. Their cardinalities would be equal, contradicting \(B\ne C\).
\end{proof}

Consequently, once the missing-lowest-digit branch has been handled, there is a full comparison in at least one shore: otherwise Lemma~\ref{lem:starclassification} applies to both, contradicting Proposition~\ref{prop:mutualstars}. Notice that this argument requires no centre-size bound and no assumption on the cardinality of either original set. The use of squares is exact: a lowest triple fixes all three retained prefixes.

%% file: sections/06-both-full.tex
\section{Full comparisons on both shores}\label{sec:bothfull}

We start with the actual local consequence of a full comparison; no projected line is treated as a literal line.

\begin{lemma}[Primitive cube contrast]\label{lem:cubecontrast}
Suppose \(X\) has a full comparison. In each retained cube of \(Y\), write its indicator as the \(0,1\)-matrices \(A_k(i,j)\), indexed by the actual third top tag \(k\). Then every alternating rectangle contrast
\[
 A_k(i,j)-A_k(i',j)-A_k(i,j')+A_k(i',j')
\]
is independent of \(k\). The statement remains true after peeling any disjoint collection of literal complete top lines from the cube.
\end{lemma}
\begin{proof}
Relative prime-square bases isolate each retained triple in the zero at the full comparison. Independent Galois conjugation yields vanishing of all fully mixed nontrivial Fourier coefficients of its top-digit indicator. Equivalently the projection of the indicator onto the product of the three zero-mean coordinate subspaces is zero. Testing against the tensor of three coordinate differences proves exactly the contrast identity. Each literal complete top line has a zero fully mixed moment, so removing it preserves this identity.
\end{proof}

\begin{lemma}[Line-free primitive cubes]\label{lem:cycliccube}
A nonempty retained cube satisfying Lemma~\ref{lem:cubecontrast} but containing no literal full top line has the following form. There is an integer \(2\le k\le\min(p,q,r)\) and surjections of the three actual top-label sets onto \(C_k\), denoted by \(a,b,z\), such that
\[
 A(i,j,t)=1_{\{z(t)\in[a(i),b(j))\}},
\]
where the interval is clockwise cyclic and empty when its endpoints coincide. Every actual label belongs to at least one occupied cell. If \(k\ge3\) every axis has a pure top comparison inside the cube; if \(k=2\), every odd-prime axis has such a comparison.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cubecontrast} the difference of any two planes is additive in the row and column labels. A nonzero additive difference of distinct \(0,1\) planes takes values in \(\{-1,0,1\}\). If only one of its two integer potentials varied, or if the difference were a nonzero constant, some complete line would change from zero to one or vice versa. Both are forbidden. Integer potentials may be chosen by taking differences from a base row and base column. Each must therefore have oscillation exactly one, with their extrema giving \(-1,1\). Consequently the difference from a fixed baseline plane has form
\[
 1_U(i)+1_V(j)-1
\]
with \(U,V\) proper and nonempty. For different nonbaseline variants, subtraction shows that their first sets must be strictly nested (otherwise the first potential has oscillation two, or is constant) and likewise for the second sets; nesting directions must be opposite, since otherwise a value of absolute magnitude two occurs. Order the variants with \(U\) increasing and \(V\) decreasing, the baseline having index zero. There must be more than one variant, or every occupied location would give a whole line in the third direction.

Write \(a(i)\) for the first nonbaseline index at which \(i\in U\), or \(k\) if none; write \(b(j)\) for one plus the last index at which \(j\in V\), using the baseline index zero. Strict nesting and proper nonempty endpoints imply both maps are onto \(\{1,\dots,k\}\), identified with \(C_k\). The index \(z\) of the actual plane is onto by definition. A baseline one must vanish in some later variant, since otherwise it gives a whole third-axis line; conversely a negative switch can only remove a baseline one. Thus the baseline is exactly \(1_{\{a>b\}}\). Including every variant, its value at index \(\ell\in\{0,\dots,k-1\}\) is
\[
 1_{\{a>b\}}+1_{\{\ell\ge a\}}+1_{\{\ell<b\}}-1 .
\]
This is the claimed interval indicator, including the cyclic wrap case. In particular \(k\le\min(p,q,r)\). Every group on every axis participates in an occupied cell, hence each actual label does too. If an axis has more than \(k\) actual labels, a repeated group immediately gives a pure top comparison. When \(k\ge3\), also for an axis with no repeated group there are suitable fixed other coordinates giving at least two allowed groups on that axis: choose a cyclic interval of length \(k-1\) for the third coordinate, or fix one endpoint and the plane index so that at least two choices of the other endpoint include it. This establishes the comparison assertions.
\end{proof}

\subsection{Overlap, singleton directions, and crossed directions}
For any shore \(S\) let \(J(S)\subset\{p,q,r\}\) be exactly the set of axes of actual pure top comparisons on \(S\). If both shores have full comparisons, their retained cubes admit the greedy peeling in Lemma~\ref{lem:cycliccube}: remove literal full lines until none remain, with no new points introduced. A nonempty residual has at least both odd-prime directions in \(J(S)\). Thus \(J(S)=\varnothing\) is impossible for a nonempty shore, and if it is a singleton the entire shore is a union of literal lines in that direction. In particular it has the whole top period. Proposition~\ref{prop:period} and the appropriate common-complement endpoint of Section~\ref{sec:endpoints} close that branch.

If an axis \(t\) belongs to \(J(X)\cap J(Y)\), each shore has uniform lowest \(t\)-marginal by the opposing pure zero. For any native lowest labels \(u,v\), consider the coordinate projection onto the actual rows of \(X\) with label \(u\), and the orthogonal projection onto the actual Fourier columns of \(Y\) with label \(v\). They commute: between rows of different lowest \(t\)-labels the full \(t^2\) order makes every separate source lowest-label subtotal vanish, by relative cyclotomic separation. Their product is an orthogonal projection of trace
\[
   \frac{|X_u||Y_v|}{n}=\frac{n}{t^2}.
\]
It follows that \(t^2\mid n\). If two distinct axes are shared, their two full squared factors divide \(n\) and Lemma~\ref{lem:coindex} closes the branch.

The nonterminal case must therefore have two distinct two-element sets of pure directions with exactly one common axis. Denote that axis by \(A\), and the other two by \(B,C\), so \(J(X)=\{A,B\}\), \(J(Y)=\{A,C\}\). If both omitted axes are odd, all cubes peel entirely into lines in the respective two directions: a residual would realize its omitted odd direction by Lemma~\ref{lem:cycliccube}. If an omitted axis is binary, there is a possible two-plane switch from the same lemma, requiring the separate conversion below. These are actual statements about the literal original sets.

\subsection{The crossed literal-line case}
Suppose that the two shores have the pure direction sets \(J(X)=\{A,B\}\), \(J(Y)=\{A,C\}\) and that every cube is entirely peelable on both shores. Within each cube the lines have one orientation. Indeed, a line of each of the two orientations in differing top tags of the omitted axis would cross at the same horizontal location and give the forbidden pure top comparison; in the same top tag the primitive contrast identity and the absence of an omitted-axis repeat make its indicator additive whenever all planes are line unions. Thus a cube cannot require both orientations. If either shore uses only one orientation globally, it has a literal whole period, already handled. We assume both directions actually occur on each shore.

The common pure direction \(A\) forces \(A^2\mid n\) by the trace argument above. In the following write \(m=n/A^2\), and use the horizontal group \(H=C_{B^2}\times C_{C^2}\). For each actual lowest \(A\)-label \(u\) on \(X\), let \(\mu_u(x)\) be the number of original top \(A\)-tags at horizontal address \(x\), divided by \(A\); define \(\nu_v(y)\) analogously on \(Y\). Every lowest \(A\)-slice has \(n/A\) points. After merging identical horizontal addresses and stripping row and column phases, the normalized Fourier block is
\[
 W_{u,v}(x,y)=\sqrt{\mu_u(x)\nu_v(y)/m}\,\chi_y(x).
\]
It is an actual partial isometry of rank \(m\): the original pair of commuting lowest-label projections intersects in dimension \(m\), and merging the proportional rows and columns of the corresponding block by normalized coordinate vectors preserves its nonzero singular values. In particular its norm is at most one. The weights have total \(m\) on each side and lie in \([0,1]\). A unit atom is an actual full \(A\)-line. Nonunit atoms of \(\mu_u\) occur in complete \(B\)-top cycles with the same actual top-\(A\) label set and weight \(k/A\); nonunit atoms of \(\nu_v\) occur in \(C\)-top cycles.

Absence of pure \(C\)-top comparisons on \(X\) implies the cap
\begin{equation}\label{eq:wedgecap}
 \sum_{x_C\bmod C=c}\mu_u(x_B,x_C)\le1
 \qquad (x_B\text{ exact});
\end{equation}
the actual \(A\)-tag subsets at distinct \(C\)-top tags are disjoint. On \(Y\) the cap is the same with \(B,C\) exchanged. Hence \(m\le\min(B^2C,BC^2)\). The actual pure \(B,C\) comparisons supply \(BC\mid n\), so
\begin{equation}\label{eq:wedgecard}
 m=BCd,\qquad 1\le d\le\min(B,C).
\end{equation}

\paragraph{Unit-anchor exit.}
A unit row of any \(W_{u,v}\) has squared norm one, and is therefore orthogonal to every other row (the row Gram is a projection). If some unit address of \(\mu_u\) and another occupied address have different lowest labels in both horizontal coordinates, every \(\nu_v\) has a weighted full primitive \(B^2C^2\) zero. All its fractional \(C\)-cycles vanish separately at that order. Removing them leaves an actual \(0,1\) unit indicator with additive table in every retained horizontal cube, by relative bases and Fourier inversion. Its full lines cannot be in direction \(B\), by the absence of a pure \(B\)-top comparison in \(Y\). Thus every occupied unit grid is a union of \(C\)-lines. Units are actual full \(A\)-fibres; the fractional cycles already preserve their actual \(A\)-tags. Original \(Y\), not just its weighted projection, is completely \(C\)-top periodic. The transposed argument for a unit of \(\nu_v\) yields an original \(B\)-period on \(X\). We use the literal-period receiver of Proposition~\ref{prop:period} and Section~\ref{sec:endpoints}.

\paragraph{No unit-anchor case.}
Suppose no such comparison is available on either shore. At every unit atom, all lowest horizontal labels of its core lie on the coordinate cross through that atom. For a unit-bearing \(\mu_u\), the cap bounds total mass by \(B(B+C-1)\): at the anchor \(C\)-label there are at most \(B^2\) exact \(B\) addresses, and at each other \(C\)-label at most \(B\). The transposed bound is \(C(B+C-1)\). Together with \eqref{eq:wedgecard} this forces \(m=BC\). Furthermore, the number of unit atoms in any \(\mu_u\) is divisible by \(B\): the fractional mass is a multiple of \(B/A\), and \(m\) is a multiple of \(B\). The corresponding number for \(\nu_v\) is divisible by \(C\).

Assume \(B<C\), interchanging shores and names otherwise. A unit-bearing \(\mu_u\) cannot have constant lowest \(C\)-label, since its cap would give \(m\le B^2\). If its units occupy more than one lowest pair, the cross condition forces all its addresses to have the same lowest \(B\)-label. In that case the cap saturates for every exact \(B\) and lowest \(C\). The underlying original points at each fixed lowest \(A,B,C\) (except varying \(C\)-top) form a graph of the \(C\)-top tag over all top \((A,B)\) pairs: the disjoint actual \(A\)-label sets attain the cap. At any fixed lowest \(C\), different occupied top-\(C\) planes cannot use opposite line orientations, since their full lines would intersect in the same \((A,B)\) location of this graph. Hence a bin containing a unit contains exactly \(B\) unit addresses, one over each \(B\)-top label. If units occupy a single lowest pair instead, their count is divisible by \(B\) and bounded by \(B\) by the cap, so the same unit graph exists. Thus in every unit-bearing \(\mu_u\) there is a unit graph of size \(B\), all with one lowest horizontal pair.

We next rule out constant lowest \(B\)-label for a unit-bearing \(\nu_v\). Let \(G\) be the preceding \(B\)-unit graph in some \(\mu_u\). Distinct points of \(G\) cannot have the same \(C\)-top label, for their rows would be proportional on \(\nu_v\), contradicting saturated orthogonality. Comparing two such rows gives a pure order-\(C\) zero of \(\nu_v\) and makes every lowest \(C\)-bin have mass \(B\). In each such bin, the literal \((A,C)\)-planes with different \(B\)-top labels are disjoint on projection (there is no pure \(B\)-top comparison). If one plane contained an \(A\)-line and another a \(C\)-line, these would intersect. Hence all planes in that bin have the same orientation. A bin consisting only of fractional \(C\)-lines has mass in \((C/A)\Z\), impossible for mass \(B\). Every such bin is therefore a union of \(A\)-lines and all weights of \(\nu_v\) are units.

Since \(C>B\), among these real source rows, one for each lowest \(C\)-label, two have the same \(B\)-top label. They give a \(B\)-trivial full \(C^2\) weighted zero on every \(\mu_u\). If two distinct \(B\)-top labels occur anywhere, there is also a pair with distinct lowest \(C\)-labels and distinct \(B\)-top labels: otherwise the sets of \(B\)-top labels over all nonempty lowest \(C\)-bins would all be the same singleton. This yields the mixed order \(BC^2\) zero. Galois conjugation supplies every primitive slope of each type. Merge actual \(B\)-top aliases in \(\mu_u\), which is legal because of the fixed lowest \(B\)-label on the source. The norm bound on the actual partial isometry makes each merged atom at most one. Relative \(C^2\) separation and Fourier inversion on \(C_B\) make these merged weights constant among all \(C\)-top children at each fixed lowest pair. An existing unit remains a unit. No unit can be created solely from fractional cycles, whose merged masses lie in \((B/A)\Z\), since \(B\nmid A\). Therefore a complete \(C\)-cycle of merged units comes from \(C\) actual old unit addresses with the same lowest pair. Two have equal \(B\)-top label, since \(C>B\), contradicting the excluded original pure \(C\)-top comparison. If instead \(\nu_v\) has just one \(B\)-top label, its entire exact \(B\)-coordinate is fixed. Merge all \(B\)-addresses of \(\mu_u\); the same norm and fractional-mass argument gives \(C\) actual units of common lowest \(C\)-label. Two distinct lowest \(B\)-labels among them would force the whole core into that lowest \(C\)-label, already contradicted by the cap. They therefore share lowest \(B\) too, and the same pigeonhole contradiction follows. This excludes the wrong constant-axis case without any claim that all weighted spectra are ordinary.

It follows that each unit-bearing core on either side has a unit graph over its own cycle direction, of respective sizes \(B,C\), at a single lowest pair. In fact all such cores have constant lowest \(B\) on \(X\) and constant lowest \(C\) on \(Y\). To see this, pair any two such graphs. Their mutual \(B\)-by-\(C\) submatrix factors into one row and one column phase, since the product of two top digits vanishes in a squared coordinate. Its only singular value equals one, by \(m=BC\). The full contraction must send its unit right singular vector to the left singular vector with exactly zero outside this row graph. If an outside data address has the same lowest \(C\) but a different lowest \(B\) from the anchor, this equality is a nontrivial vanishing sum of \(C\) many \(B\)-th roots, obtained after stripping the common phase of the unit columns. Such a sum is impossible as \(B\nmid C\). The cross condition excludes variation on both lowest axes. Thus the whole \(\mu_u\) is lowest-\(B\) constant, and the transposed reasoning makes every \(\nu_v\) lowest-\(C\) constant. We have obtained the actual graph atlas, with a graph over \((A\text{-top},B\text{-top},C\text{-low})\) on every unit-bearing \(X\)-slice, and its transposed counterpart on \(Y\). Unitless slices are literal unions of cycles in their horizontal direction.

\paragraph{Completion of the graph atlas.}
We now have \(n=A^2BC\) and \(B<C\). A real unit graph in a lowest-\(A\) source slice has \(C\) distinct top-\(C\) labels and only \(B\) possible top-\(B\) labels. Choose two that share the latter; their old full \(A\)-lines permit comparison with every top-\(A\) difference. Fourier inversion in the old lowest \(A\)-label then isolates a primitive \(C\) zero in each actual \(X_u\), giving exactly \(AB\) points over every lowest \(C\)-label \(\delta\). A unitless \(X_u\) therefore has exactly \(A\) literal \(B\)-top lines in each such bin.

Choose a unit-bearing source slice \(Y_v\); it has one lowest \(C\)-label and by cap saturation realizes every lowest \(B\)-label. If all of \(Y\) has this lowest \(C\)-label, the missing-digit reduction and coindex lemma apply in \(C_{A^2}\times C_{B^2}\times C_C\), since \(A^2C\mid n\). Otherwise choose a source point of different lowest \(C\)-label, necessarily from a different lowest \(A\)-slice, and a point of \(Y_v\) with the same lowest \(B\)-label. Their comparison has full \(A^2,C^2\) orders and \(B\)-order at most \(B\). Relative separation in \(A,C\) isolates each real data bin \((u,\delta)\). If a top-\(A\) label is missing in a unitless bin, primitive \(A\) separation forces each of the occupied-label coefficients to vanish. For a fixed occupied top-\(A\) label, no two different full \(B\)-lines can occur with the same \(C\)-top: if the lowest \(B\)-labels differ, this would be a pure \(B^2\) comparison in \(X\), impossible because \(Y\) already has its pure \(B\) zero and \(v_B(n)=1\); if they agree, they are the same line. Also each fixed top-\(A\) and lowest \(B\) can support at most one line, by the absence of a pure \(C\)-top comparison. Thus there are at most \(B<C\) possible \(C\)-top tags and the coefficient at any occupied tag is a single nonzero \(B\)-phase times the positive size of a line. Primitive \(C\) separation with a missing child cannot give zero. This contradiction proves that all \(A\) top tags occur exactly once as line indices at every unitless bin.

Consequently the same original complement works for every \(X_u\), and hence for \(X\): free lowest \(B\)-shifts and free top \(C\)-shifts, with zero \(A\)-shift. In a unit-bearing slice the real graph contains every \((A\text{-top},B\text{-top},C\text{-low})\) once, with lowest \(B\) fixed. In a unitless slice the preceding conclusion gives one exact \((B\text{-low},C\text{-top})\) per \((A\text{-top},C\text{-low})\), with a whole \(B\)-top line. In either case the target's \(A\)-coordinate and lowest \(C\)-label select the bin; the unique lowest \(B\) correction determines the needed top \(B\)-label after its carry, and the top \(C\) correction is unique. This proves the original tiling. Fourier inversion of this tiling, whose complement has pure zeros precisely at order \(B\) on the \(B\)-axis and order \(C^2\) on the \(C\)-axis, gives the pure orders \(A,A^2,B^2,C\) on \(X\), exhausting their budgets. In particular \(X\) has no pure order \(B\) or \(C^2\) zero.

We need one further cap count for the source. In a unitless source slice \(Y_v\), put
\[
 M_{v,b}=|Y\cap\{A\text{-low}=v,B\text{-low}=b\}|/(AC).
\]
These numbers lie in \(A^{-1}\Z\) since that slice is a union of actual \(C\)-top lines. If there is a unitless data slice \(X_u\), apply the literal \(B\)-line and \(C\)-line Fourier transforms to the actual block between these two slices. They separate the source lowest \(B\) and the data lowest \(C\). On the corresponding block the squared Hilbert--Schmidt norm is
\[
 \frac{|X_{u,c}|}{AB}M_{v,b}=M_{v,b},
\]
because \(|X_{u,c}|=AB\). This block is a partial isometry (the mode spaces are orthogonal coordinate spaces in the actual transformed block); hence its squared norm is an integer rank. If no \(X_u\) is unitless, each lowest \(A\)-slice has one lowest \(B\)-label. Were all of \(X\) to have one lowest \(B\)-label, the missing-digit reduction would give the smaller coindex \(A^2B\mid n\). Otherwise choose a lowest \(B\)-class comprising \(0<\ell<A\) lowest \(A\)-slices. Cross-class row differences have full \(A^2,B^2\) orders, so relative separation makes the joint source lowest-\((A,B)\) projection preserve this class. Its integer trace there is \(\ell |Y_{v,b}|/A\). Primality forces \(A\mid |Y_{v,b}|\), and the literal \(C\)-period gives \(C\mid |Y_{v,b}|\); thus \(M_{v,b}\in\Z\) also in this case.

If \(X\) realizes a mixed top \(AB\) comparison, together with both pure directions it makes the actual source lowest \((A,B)\)-table uniform. This gives \(M_{v,b}=1\). Otherwise in a unit-bearing data slice take a unit graph at one lowest \(C\)-label, with top-\(C\) placements \(g(j)\) indexed by all top-\(B\) digits \(j\). Then \(g\) is injective: equality for two distinct \(j\)'s, using their full \(A\)-lines, would supply a mixed top \(AB\) comparison. Merge source top-\(B\) aliases (the data lowest \(B\) is fixed) and transform its literal \(C\)-cycles. In the resulting actual normalized block the chosen graph at its lowest \(C\)-label supplies the ordinary row addresses \((j,g(j))\) in \(C_B\times C_C\), with source weights \(\lambda\in A^{-1}\Z_{\ge0}\) of total mass \(B\), having lowest \(B\) row sums \(M_{v,b}\). Pairwise orthogonality of these saturated rows makes every mixed primitive \(BC\) moment of \(\lambda\) vanish, since every distinct pair changes both coordinates. Hence the array \(\lambda\) is additive. An empty row would force every occupied row constant on all \(C\) columns, with its integer row mass then a positive multiple of \(C\) (as \(A,C\) are coprime). This is impossible since total mass is \(B<C\). All \(B\) row sums are therefore positive integers with sum \(B\), and equal one. We have proved \(M_{v,b}=1\) in every unitless source slice.

Suppose some actual row pair of \(X\) has full \(A^2,B^2\) comparison orders and order exactly \(C\). Fix a unitless \(Y_v\) and lowest \(B\)-label \(b\); there are exactly \(A\) original \(C\)-top lines there. If a top-\(A\) label is missing, relative \(A^2,B^2\) separates the actual lowest labels, and the primitive \(A\) relation makes every occupied top-\(A\) coefficient zero. At that fixed top-\(A\), the \((B\text{-top},C\text{-low})\) line labels are a matching: same lowest \(C\) with different top \(B\) gives forbidden pure \(B\)-top in \(Y\), while the same top \(B\) with different lowest \(C\) gives a pure \(C^2\) comparison in \(Y\), impossible because \(X\) has its pure \(C\) mark and \(v_C(n)=1\). In the primitive \(B\) moment every coefficient is therefore either absent or a single nonzero \(C\)-root times the common size of a line. If any coefficient is absent, equality of coefficients forces all to be zero; if all are present, their distinct lowest \(C\) labels make the coefficients unequal. The contradiction shows all \(A\) top digits occur exactly once. We have the transposed graph atlas for the source, which tiles with free lowest \(C\)-shifts and free top \(B\)-shifts, zero \(A\)-shift.

Finally suppose no such actual comparison occurs. A whole original \(B\)-period on \(X\) again gives the true common-complement period receiver. Otherwise some unit-bearing data slice, at some fixed lowest \(C\)-label \(\delta\), has a graph whose top \(C\) tag varies across top \(B\) labels; the unitless slices are already whole \(B\)-periodic. The graph is a function only of top \(B\) at such a nonperiodic bin, because every occupied plane is a union of \(A\)-lines. If any row in a different lowest \(A\)-slice at this lowest \(C\)-label had a different lowest \(B\)-label, comparing with a graph unit of different top \(C\) would give the excluded full \(A^2,B^2\), order-\(C\) comparison. Thus at the entire original lowest \(C\)-label \(\delta\), the lowest \(B\)-label is constant. A mixed order \(BC^2\) zero of \(X\) would, by relative \(C^2\) separation, make its actual top \(C\)-counts uniform at this \(\delta\), since the \(B\)-phase is constant there. But the bin has precisely \(A^2B\) points, not divisible by \(C\). This rules out that mixed zero. The pure orders \(B,C^2\) were already excluded. Consequently the same explicit complement proposed for \(Y\), with free top \(B\)-shifts and free lowest \(C\)-shifts, packs: any collision would give a nonzero difference of \(Y\) at one of these three forbidden orders of \(X\). Its size fills the group with \(Y\), proving a tiling. This completes the crossed literal-line case.

\subsection{The binary switch}\label{sec:binary-switch}
It remains to justify the reduction when the omitted direction of one of the two shores is binary. Rename the common prime \(A\), the binary prime \(B=2\) omitted from \(J(Y)\), and the odd prime \(C\) omitted from \(J(X)\). The first shore has a literal \(A/B\)-line partition. For a retained cube of \(Y\), the two actual binary top planes have equal mixed \(A,C\) contrasts, and their projections to the \((A,C)\)-plane are disjoint because \(Y\) has no pure binary top comparison. Their difference is therefore additive with entries \(0,\pm1\). If just one potential varies (or both are constant), both planes are additive line unions in the same direction. If both potentials vary, their integer oscillations are one, and the difference is
\[
 -1+1_U(i)+1_V(j)
\]
with \(U,V\) proper nonempty subsets of the top \(A,C\) labels. Disjointness makes the two actual planes exactly the two opposite rectangles \(U\times V\) and \(U^c\times V^c\). Call this a switch.

Use the same actual weighted block \(W_{u,v}\), the same cap \eqref{eq:wedgecap} and the same cardinal constraint \eqref{eq:wedgecard} as above. These caps use only the absence of the corresponding pure comparisons, and apply also to a switch. A switch has a genuinely nonzero weighted full primitive \(B^2C^2\) moment on its source core: at its fixed retained horizontal labels the top-\(B\) contrast of the actual weighted table has values \(|U|/A\) on \(V\) and \(-|U^c|/A\) on \(V^c\), rather than a constant. Here the relative separation isolates that actual retained cube. Thus if any switch exists, no actual \(\mu_u\) unit anchor can make a comparison changing both lowest horizontal labels, since it would force all the \(\nu_v\) moments at that order to vanish. If the entire \(X\) uses one direction, we have its whole period; otherwise there is at least one actual unit-bearing \(\mu_u\). The cross bound on that one core alone gives
\[
 m\le B(B+C-1)<2BC,
\]
and \(m=BC\), since \(B=2<C\). This step requires no unit on the switch side.

Exactly as in the preceding no-anchor proof, in a unit-bearing \(\mu_u\) the unit count is divisible by \(B\); it cannot be lowest-\(C\) constant, by the cap. There is a genuine \(B\)-unit graph at one lowest pair, with every top \(B\) tag. Choose an actual occupied address of different lowest \(C\), which exists because \(m=BC>B^2\). It has the same lowest \(B\) by the cross condition. Comparison with the unit graph gives weighted zeros on every \(\nu_v\) at full \(C^2\), with both trivial and nontrivial \(B\)-top phases. Independent conjugation in \(C\) permits the primitive \(C\)-slopes to be matched. Relative separation of the lowest \(C\)-label followed by Fourier inversion in the binary lowest label makes the merged weights, forgetting binary top, constant over \emph{all} top \(C\) tags at every fixed lowest pair. A switch would have weights \(|U|/A\) and \(|U^c|/A\) on its two nonempty groups of \(C\)-tags, which cannot be equal since \(A\) is odd. Thus all switches are excluded. If \(Y\) has only one actual line direction it is periodic; otherwise the literal crossed theorem applies to both shores.

Every branch with a full comparison on each shore has now been assigned a tiling exit, with all binary-period exits using the actual common-complement theorem, not a mere individual tiling statement.

%% file: sections/07-one-full.tex
\section{Exactly one shore has a full comparison}\label{sec:onefull}
Rename the full-comparison shore \(X\). The other shore \(Y\) has full lowest marginals and no full comparison, so Lemma~\ref{lem:starclassification} makes it a full three-arm lowest star. Translate its centre to zero. Write \(Y_D\) for the noncentral arm of direction \(D\), and \(Y_0\) for the actual centre.

For each arm let \(P_D\) denote the orthogonal projection on the corresponding actual Fourier columns in the normalized row space of \(X\). They are mutually orthogonal; together with the centre projection they sum to the identity. Each \(P_D\) preserves the lowest \(D\)-partition of the data: between different lowest \(D\) data labels, the original full \(D^2\) comparison separates subtotals over the actual source lowest \(D\)-labels. Note that the arm conditions on the other two source coordinates are merely lowest-label conditions, not equalities of exact coordinates.

\subsection{A pure top comparison on the full-comparison shore}
Assume \(X\) has a pure top comparison along \(A\), where the other primes are \(B,C\). Lemma~\ref{lem:starmask} makes every occupied actual retained cube of \(X\) a partial \(A\)-line, with exactly \(k_\lambda\) points for its lowest triple \(\lambda\), \(1\le k_\lambda\le A\). The other two top labels are constant within that cube. The actual source lowest \(A\)-marginal is uniform. Both other arms and the centre have constant restricted column values on every such cube, since their lowest \(A\)-label is zero. Thus their projections annihilate zero-sum vectors on each cube. The complementary \(P_A\) acts as identity there, and the normalized cube constants span a reducing space for all projections.

If the centre is empty, there are precisely three projections on this reducing space, preserving their own lowest direction and summing to identity. Between cubes differing in two or three lowest coordinates each changed-arm projection vanishes; any remaining block vanishes too by the sum. Across a single-direction edge only the two other-arm scalar blocks can be nonzero, and these are negatives of each other. Two nonzero edges meeting at a cube in different directions \(D,E\) are impossible: the product of the two appropriate different-arm projections (first preserving \(E\), second preserving \(D\)) between their endpoints has just the shared corner as a possible intermediate; it is a product of two nonzero scalars, whereas the projections are orthogonal. Consequently all connected components of these scalar blocks are straight lines in one direction or are isolated cubes. The projection preserving the direction of a component is diagonal there. For either of the other directions \(D\ne A\), its diagonal on a cube is \(k_\lambda |Y_D|/n>0\); the other non-\(A\) arm also has positive diagonal, so it cannot be one. Thus nontrivial components can only run in direction \(A\); isolated cubes are likewise impossible. On such a component the preserving \(A\) projection has diagonal \(1-k_\lambda/A\) by the uniform \(A\)-marginal; idempotence forces it to be zero because \(k_\lambda>0\). Hence every cube is a full \(A\)-line.

For a nonempty centre, the full comparison on \(X\) makes the actual centre cube have primitive triple zero. Peel all disjoint available complete literal top lines. Absorb the column projection of every peeled line into its corresponding arm projection: a whole source top line in direction \(D\) vanishes between distinct actual lowest data \(D\)-labels. These remain orthogonal projections preserving their indicated directions. If the centre is fully peeled, the scalar argument just given applies unchanged, since the non-\(A\) absorbed projections still annihilate all cube zero-sums. If any centre lines were absorbed into \(P_A\), its constant-space diagonal becomes
\[
 1-k_\lambda/A+k_\lambda |L_A|/n,
\]
where \(L_A\) is the absorbed collection. It is strictly less than one because the other arms are positive, but strictly greater than zero; diagonal idempotence is impossible. Otherwise the same equation forces \(k_\lambda=A\). Thus the fully peeled case gives a literal whole period (or impossibility).

\paragraph{Nonempty residual centre.}
Let \(Z\subset Y_0\) be the nonempty line-free remainder. It has the actual cyclic-box description of Lemma~\ref{lem:cycliccube}. In particular every odd axis has a true pure top comparison on \(Z\).

Choose an odd prime \(D\ne A\), and denote the other two primes by \(E,F\). In a fixed actual lowest-\(D\) slice of \(X\), let \(W_d(e,f)\) count rows with lowest \(E,F\) labels \(e,f\) and top \(D\)-label \(d\). These tables are integer nonnegative and have pairwise disjoint supports for different \(d\): in a cube only the \(A\)-top varies. For an actual source arm point \(y\in Y_D\) and residual point \(z\in Z\), their column restrictions to this data slice are orthogonal, since the arm projection preserves that slice and is orthogonal to the residual projection. Their exact top comparison on \(E,F\) has differences \((u-u_0,v-v_0)\), say, and the lowest \(D\)-label of \(y\) is \(s\ne0\). The equality reads, up to a nonzero phase,
\[
 \sum_d\zeta_D^{sd}\widehat W_d(u-u_0,v-v_0)=0.
\]
Thus all the coefficients \(\widehat W_d(u-u_0,v-v_0)\) are equal, including any from empty tables. We emphasize that it gives equality rather than separate vanishing.

If one such horizontal comparison is mixed, Galois conjugation implies all differences \(W_d-W_{d'}\) are additive. Disjointness and \(D\ge3\) now imply each \(W_d\) itself is additive: for any fixed row pair \(e,e'\) the vector \((W_d(e,f)-W_d(e',f))_d\) has at most one positive and one negative coordinate, hence median zero (or use its middle entry in sorted order). The identical alternating contrasts of the tables say the vectors for two different \(f\)'s differ by a common constant in every component. Their zero medians force that constant to vanish. Therefore all rectangle contrasts of each table vanish.

The projected support of \(Z\) on either pair of axes is the complement of matched group rectangles in the actual cyclic partition: for the two endpoint maps the interval is nonempty precisely when endpoints differ, and for a plane index and an endpoint the sole forbidden group is the one that admits no other endpoint producing membership. Consider the horizontal label pair of an actual \(Y_D\)-arm point.
\begin{itemize}
\item If it belongs to the actual residual projection, comparing with a matching residual point supplies a pure full \(D^2\) comparison. Along with the residual pure top \(D\) comparison, it implies \(D^2\mid n\) by the pure-order bound.
\item If it is in a hole, there are residual points giving a pure \(E\) comparison and a pure \(F\) comparison (keep one coordinate and change the matched group of the other). There is also a mixed comparison unless the cyclic partition has just two groups and both hole groups are singletons. In the mixed case the median argument makes each \(W_d\) additive, and the pure comparison equalities force their pairwise differences to be constant (the row and column marginal contrasts vanish). Disjoint nonnegative supports then allow at most one nonempty table: two positive disjoint tables cannot differ by a constant. Its difference from an empty table makes it a positive constant on the full \(E\)-by-\(F\) grid. Every occupied lowest \(D\)-slice therefore has a full retained grid with constant cube size. The residual pure top \(D\) comparison makes the data's lowest \(D\) marginal uniform, so all slices occur and their constant size is the same \(k\). Now \(n=kABC\). If \(A\) is odd the residual pure top \(A\) comparison plus the original pure top \(A\) gives \(A^2\mid n\) by the commuting-projections trace; hence \(k=A\). If \(A=2\), some actual pure top \(A\) comparison already requires \(k\ge2\), so again \(k=A\). We obtain a literal whole \(A\)-period.
\item If all horizontal labels of the arm are exceptional holes, there is at most one such label pair. Indeed with two groups a partition of an odd prime label set has at most one singleton, and at least one of \(E,F\) is odd; the forbidden matched corner fixes the other group as well. The complete odd \(D\)-arm has at least two distinct noncentral lowest \(D\)-labels, with the same exact horizontal coordinates. These yield the pure full \(D^2\) comparison as in the first case.
\end{itemize}
We conclude for every odd \(D\ne A\) that either the whole original \(A\)-period holds, or \(D^2\mid n\). If \(A\) itself is odd then the residual supplies its pure top comparison too and \(A^2\mid n\), as above. If \(A=2\), both other axes are odd. Thus in the absence of a whole \(A\)-period two full squared factors divide \(n\), and Lemma~\ref{lem:coindex} proves both tilings. The whole period is handled by the common-complement receiver. This finishes the pure-top branch.

\subsection{No pure top comparison, centre absent}\label{sec:purefree-empty}
Assume now that \(X\) has no pure top comparison and \(Y_0=\varnothing\). A triple top comparison on \(X\) would, by the star mask, force all three arm counts per label to be positive constants \(a_p,a_q,a_r\) and the centre cardinality to be \(a_p+a_q+a_r\); this contradicts the empty centre. Every nontrivial comparison inside a cube changes exactly two axes. All three pair types cannot occur globally: their three mask equations would yield \(p a_p=q a_q=r a_r=n/2\) and hence
\[
 |Y_0|=\frac n2(1/p+1/q+1/r-1).
\]
The parenthesis cannot equal zero (multiply by \(pqr\) and reduce modulo \(p\)). There are at most two global pair types, sharing one axis if two occur. Thus each nontrivial cube is a planar matching, with two varying top coordinates both injective and the third top coordinate fixed: on the common varying axis it is injective, and the projections onto the other two coordinate axes have Hamming distance one for every distinct pair, forcing them onto one coordinate line.

There are exactly three orthogonal arm projections summing to identity, preserving their own lowest coordinate. As before all offblocks changing at least two lowest labels vanish, and on a single-coordinate edge two eligible blocks are negatives. Let \(S\) be a nontrivial planar matching cube with active axes \(A,B\) and inactive axis \(C\). On any edge incident to \(S\) changing lowest \(A\) or \(B\), the eligible projection along \(C\) has constant image within \(S\), since its actual source lowest other coordinates are zero. Hence both eligible blocks have only constant incoming support there. Consider a cube \(T\) differing only in lowest \(C\). For any pair of rows from \(S,T\), write their top \(A,B\) labels as \((i,j),(i',j')\). The offblock identity between arm projections gives
\[
 \sum_{s\ne0}u_s\zeta_A^{(i-i')s}+
 \sum_{t\ne0}v_t\zeta_B^{(j-j')t}=0.
\]
The coefficients are in the cyclotomic field of the \(C\)-axis and independent of these top labels, because the retained \(A,B\) labels are common and the corresponding opposite arm's lowest label is zero; the source \(C\)-low is also zero. If some cross pair differs in both top labels, relative prime independence forces both coefficient families constant, say \(u_s=u,v_t=v\), with \(u+v=0\). Any other cross pair sharing just one label gives \(Au=0\) or \(Bv=0\); one sharing both gives \((A-B)u=0\). In such coexistence the whole offblock is zero. If every cross pair differs both, the offblock is constant, so again has only constant incoming support at \(S\).

If no cross pair differs both, choose two distinct matching points of \(S\). Every point of \(T\) must project onto one of their two crossed corners. A third matching point of \(S\) would exclude both, so \(|S|=2\) in this alternative. Comparing a crossed corner against the two chosen points forces both coefficient families constant, giving \((A-1)u=v\) and \((B-1)v=u\); distinct primes make these imply zero. Thus any edge changing lowest \(C\) also gives zero action on the local zero-sum subspace of \(S\).

It follows that each zero-sum vector on \(S\) has no image outside \(S\) under \(P_A\). By the actual mixed comparison inside \(S\), the \(A\)-arm count is constant \(a_A>0\) per noncentral label. As the top \(A\)-labels in \(S\) are distinct, its local compression is
\[
 P_A[S,S]=\frac{Aa_A}{n}I-\frac{a_A}{n}J,
\]
where \(J\) is the all-ones matrix. Its zero-sum eigenvalue \(Aa_A/n\) is strictly between zero and one: the mixed mask equation also has the positive \(B\)-arm term. Since the zero-sum vectors do not leak outside, this contradicts idempotence of the actual projection. Thus all occupied cubes must be singletons.

For singleton cubes use the scalar edge argument of the pure-top branch: each cube has at most one coupling direction, because the cross product of different projections at two distinct edge endpoints would have just one nonzero intermediate corner. Each component is a straight line or isolated. Its direction-preserving projection is diagonal there with diagonal \(|Y_D|/n\) strictly between zero and one, impossible for a projection. This rules out the pure-free, centreless branch.

It remains to handle the pure-free branch with a nonempty actual centre. We peel disjoint complete literal top lines from that one centre cube. We distinguish whether this leaves a nonempty line-free remainder (Section~\ref{sec:residual}) or exhausts it (Section~\ref{sec:peeled}).

%% file: sections/08-residual-grid.tex
\section{The pure-free branch with a residual centre}\label{sec:residual}
Throughout this section \(E<F<D\) are the three distinct primes ordered by size. The assumptions are those left at the end of Section~\ref{sec:onefull}: \(X\) has an actual full comparison but no pure top comparison, \(Y\) has full star lowest support, and its actual centre has a nonempty line-free remainder \(Z\) after peeling. In particular \(D\) and \(F\) are odd.

\subsection{The largest-coordinate grid}
If one cube comparison on \(X\) changes all three top coordinates, Lemma~\ref{lem:starmask} implies every nontrivial cube pair does so; each cube is then an injective matching on all three coordinates and has at most \(E\) points. Otherwise all nontrivial cube pairs differ in exactly two coordinates. Such a cube is either a planar matching, or has at most four points (choose two points differing in two coordinates; an off-plane point must project to one of their crossed corners; if the other corner also occurs they must share the off-plane label, and the original plane retains only the chosen two points). Even in the one-corner case a third point in the original plane would be forced to one of the two chosen projections by the same exact-two-differences condition. In every case the size is bounded by \(K=\max(F,4)<D\).

At each fixed lowest \(D\)-label, form the actual tables \(W_d(e,f)\) of row counts indexed by top \(D\)-label \(d\) and lowest \(E,F\)-labels. Orthogonality of the genuine \(D\)-arm projection and residual projection, localized on this actual lowest-\(D\) slice, makes their horizontal Fourier coefficients equal across all \(d\) at every measured horizontal arm-residual comparison, exactly as in the preceding section. The supports of these tables need not be disjoint here.

For an actual \(D\)-arm point whose horizontal label belongs to the actual residual projection, the identical horizontal label yields a pure full \(D^2\) comparison. If instead every such arm point belongs to an exceptional hole, the sole possible exceptional label pair (as proved in Section~\ref{sec:onefull}) again gives a pure full \(D^2\) comparison, using two distinct noncentral lowest \(D\)-labels. In either event the residual also gives a pure top \(D\) comparison, hence \(D^2\mid n\). It always supplies pure top \(F\) as well, and if it supplies pure top \(E\) we obtain \(D^2EF\mid n\), impossible by the strict cube bound \(n\le KEFD\). Thus the only surviving divisibility case is when \(E=2\) and pure top \(2\) is missing on the residual. Then \(D^2F\mid n\) while \(n<2D^2F\), so \(n=D^2F\). This also excludes the triple-only case here, since \(n\le2\cdot2FD=4FD<D^2F\). We treat the binary odd-cardinality exception at the end of the section.

Otherwise a generic hole occurs among actual \(D\)-arm projected labels. It gives mixed and both pure horizontal comparison types against real residual points. Equality of mixed moments makes each difference \(W_d-W_{d'}\) additive. Equality at the pure moments makes both marginal contrasts of that additive difference constant, so the difference itself is constant. At every \((e,f)\)-cell, at least one of the \(D\) tables has entry zero because every cube has fewer than \(D\) points. The entry-wise minimum is thus identically zero. As the tables differ by constants, they are themselves constant on the whole \(E\)-by-\(F\) grid. Pure top \(D\) on \(Y\) makes the lowest \(D\)-marginal on \(X\) uniform, so each lowest slice has the same cube size \(k>0\), and no slice is empty. We have obtained
\begin{equation}\label{eq:gridcard}
 |X|=|Y|=kEFD,\qquad 1\le k<D,
\end{equation}
with a common true top-\(D\) multiplicity profile across all horizontal lowest labels of each slice.

\subsection{Actual vertical layers with distinct top labels}
Whenever a lowest \(D\)-slice has an injective top-\(D\) profile, each used exact \(D\)-label \(z\) has a unique point over every lowest horizontal pair \((e,f)\). Consider an actual comparison between a source \(D\)-arm point and an \(E\)-arm point. It has full \(D^2,E^2\) orders. Relative separation fixes the lowest data \(D,E\)-labels, and the primitive \(D\) relation with an unused top label forces the individual moment at each used \(z\) to vanish. This moment is a sum over the \(F\) lowest labels of single primitive \(E\) phases, multiplied by the \(F\)-phases coming from the compared source top \(F\)-difference. If that difference were zero, the sum could not vanish since \(E\nmid F\). Thus it is nonzero; primitive \(F\) cyclotomic independence then makes all \(E\)-coefficients equal. Their equality says the actual top \(E\)-label of the row at \((e,f,z)\) is a function \(g_z(e)\) of \(e\) alone. The mirrored comparison with the \(F\)-arm gives the top \(F\)-label \(h_z(f)\) depending only on \(f\). Consequently each such layer is an actual product
\[
 U_z\times V_z\times\{z\},\qquad
 U_z=\{e+E g_z(e):e\in C_E\},\quad V_z=\{f+F h_z(f):f\in C_F\}.
\]
No virtual reduced spectra have been introduced. When all lowest \(D\)-slices have injective profiles, the pure full \(D^2\) moment of \(X\) is nonzero (indeed each lowest slice has \(k<D\) used top labels). Thus two distinct noncentral lowest \(D\)-labels on \(Y_D\) must have disjoint exact horizontal palettes, and each palette address can occur at most \(D\) times in one lowest label. In particular, if the \(D\)-arm count is \(a_D\) per label,
\begin{equation}\label{eq:dpalette}
 (D-1)a_D\le DEF.
\end{equation}

\subsection{Triple-only and pair-only matching grids}
We record a small algebraic fact used to synchronize layers. For two \(0,1\) tables on \(C_E\times C_F\) with equal total size and equal alternating contrasts, their difference is additive with entries in \(\{-1,0,1\}\). If both potentials vary, it has the form \(1_U+1_V-1\) with proper nonempty groups. Equal totals would require \(F|U|+E|V|=EF\), impossible modulo \(E\) or \(F\). If only one varies, a nonzero difference changes whole rows or columns with both a positive and a negative full line. This is impossible for two matching tables, or two tables of size less than \(E\), or a matching table and a single line table of size \(k>1\) (one of the signed lines would need to lie within the matching). In these cases the equal-contrast equal-total tables coincide.

Suppose first there are only triple comparisons on \(X\), so all vertical profiles are injective and the actual layer products have pointwise disjoint graph labels in both horizontal coordinates within any lowest \(D\)-slice. If \(k=E\), the \(E\)-top labels exhaust every local fibre. Original \(X\) tiles with free \(F,D\) top shifts: the target exact \(E\) and lowest \(E,F,D\) select one row, then the other top digits are corrected. Original \(Y\) packs with the complement having free lowest \(F,D\) shifts. For a difference of that complement with full \(D^2\) component, relative \(D^2\) isolates a used layer (there is an unused top child); a full \(F^2\) component within that layer has nonzero moment on its transversal graph by relative \(F^2\) separation, and the trivial component is also nonzero. If only full \(F^2\) is active, the positive count at each lowest \(F\)-prefix is \(kED=E^2D\), not divisible by \(F\). So no nonzero complement difference is an actual zero of \(X\). Cardinality gives the original tiling of \(Y\).

For \(1<k<E\), first suppose an actual source \(E\)-arm and \(F\)-arm comparison differs in top \(D\) (both lowest \(D\)-labels are zero). Relative \(E^2,F^2\) separation and the primitive \(D\) order give identical horizontal mixed moments of the \(k\)-point top matching table over each fixed lowest \((e,f)\), across every lowest \(D\)-slice. Equal total sizes and the just-proved additive difference fact make the tables identical. Fix one lowest pair \((e_0,f_0)\) to label the \(k\) bundles by their distinct pairs of top \(E,F\) tags there. Varying \(e\) with \(f=f_0\), and \(f\) with \(e=e_0\), ties each graph to that same bundle, by the product structure and pointwise disjointness. Thus \(X\) is a union of \(k\) full products of transversal graphs across all three axes, one transversal \(D\)-graph per bundle. For every nontrivial comparison whose active components are full squares, relative separation at each active lowest prefix yields, up to a positive integer multiplicity, a sum of \(k\) roots with prime divisors among \(E,F,D\), all greater than \(k\). The short-positive-sum lemma makes that coefficient nonzero. Therefore the entire lowest-digit box packs against \(Y\); cardinality would give \(n\le EFD\), a contradiction.

If every actual comparison between the two horizontal source arms has the same top \(D\)-coordinate, both arms share that actual exact coordinate. The cube mask gives \(n=Da_D+Ea_E+Fa_F\). Since \(k<E\) and the lowest marginals of \(X\) are uniform, its pure \(E,F\) marks exhaust the corresponding point-count valuations; there can be no additional full \(E^2,F^2\) pure marks. Hence the horizontal-top palettes of distinct \(E\)-arm lowest labels are disjoint (otherwise a pure full \(E^2\) comparison), giving \((E-1)a_E\le EF\), and similarly \((F-1)a_F\le EF\). Together with \eqref{eq:dpalette} this bounds \(n\) by
\[
 EF\bigl(D+D/(D-1)+E/(E-1)+F/(F-1)\bigr)<2EFD.
\]
Here \(E\ge3,F\ge5,D\ge7\) in the range \(1<k<E\); if \(E=2\) the range is empty. This contradicts \eqref{eq:gridcard}. The case \(k=1\) is handled below.

Suppose now all cube comparisons have pair types. A nonplanar cube would realize all three pair types, by comparison of the two crossed corners argument (already a single off-plane point supplies the remaining two types). Then the mask equations and the positive centre give \(E a_E=F a_F=D a_D=n/2\) and
\[
 |Y_0|=\frac n2(1/E+1/F+1/D-1)>0 .
\]
For three distinct primes this inequality is possible only for \(\{2,3,5\}\): order the primes and note \(1/3+1/5+1/7<1\), \(1/2+1/5+1/7<1\), while \(1/2+1/3+1/D>1\) gives \(D<6\). Each cube has size at most four in that case, so \(n\le120\) and the centre has size at most two by the displayed formula. The actual residual has two groups by Lemma~\ref{lem:cycliccube}; every largest-axis top tag participates in an occupied cell. Thus it has at least five points, a contradiction. This is the residual-surjectivity argument; no enumeration of small shapes is required.

Each cube is consequently planar matching. For \(k>1\), every lowest \(D\)-slice is either wholly \(D\)-active (its top \(D\) projection injective) or wholly \(D\)-inactive (a single top \(D\) tag), since the profile is common across its lowest horizontal pairs.

If all slices are active, use the actual layer products above. At fixed lowest \(D\)-label, two layer products differ in precisely one horizontal top coordinate at every \((e,f)\). Thus if their \(E\)-graphs differ at any \(e\), their \(F\)-graphs coincide everywhere and their \(E\)-graphs differ pointwise (otherwise there would be a forbidden pure \(D\)-top comparison). Symmetrically for \(F\). As a family of pairs of whole functions, the bundles are pairwise coordinate-intersecting and hence either their \(E\) graph or their \(F\) graph is fixed throughout the slice. Each \(k\)-point upper table is therefore a single horizontal row or column, with injective tags in the varying axis.

If an actual comparison between the two horizontal arms differs in top \(D\), the equal-mixed-moment argument above makes the alternating contrasts of these tables the same across the lowest \(D\)-labels. For \(k<E\) the tables must coincide by the additive-difference fact. For \(k\ge E\), an \(E\)-oriented slice is possible only at \(k=E\), where its whole \(E\)-line table has zero contrast; a proper \(F\)-line table at that size has nonzero contrast. Consequently if any \(F\)-oriented slice exists at \(k\ge E\), all are \(F\)-oriented. If \(k<F\), the proper \(F\)-line tables there must coincide: an additive difference with equal totals cannot vary in both coordinates by the coprime-area argument; variation in just one would require opposite whole signed lines, impossible because both tables are proper \(F\)-lines. Thus in each nonmaximal situation the orientation and actual tables align at all lowest slices. They give a common graph in one horizontal axis and pointwise disjoint varying graphs in the other. The actual cube moments for full-square or trivial comparison components are nonzero: when vertical is active separate its distinct top labels; if vertical is trivial the common horizontal factor is fixed and the varying primitive horizontal terms form a short sum of \(k\) roots of the varying prime, with \(k\) strictly smaller than that prime. Relative separation and the product graph structure give the same nonzero coefficients when one horizontal or vertical component is left trivial. Equivalently one may align the transversal bundles at a base pair; the fixed graph factors out, and the varying prime and \(D\) exceed \(k\). The free-lowest-digit packing contradiction gives \(k=1\). In the maximal situations every slice varies in the same exhausted axis, with \(k=E\) or \(k=F\). The tiling construction for exhaustive \(E\) above works also for exhaustive \(F\), exchanging the two horizontal names.

If instead all real horizontal-arm pairs share the same top \(D\) tag, any active cube pair of type \(D L\) for \(L\in\{E,F\}\) gives \(n=Da_D+La_L\). When the varying axis is not exhausted, \(k<L\) and thus \(L\nmid k\); uniform lowest marginals and the pure-profile bound exclude the full \(L^2\) mark of \(X\). As above \((L-1)a_L\le EF\) and \((D-1)a_D\le DEF\), so \(n<2EFD\), excluding \(k>1\). Hence every slice varies in an exhausted axis; the same \(k\) forces this axis to be identical throughout because \(E\ne F\). The exhaustive-axis complements finish this case too.

Now suppose at least one slice is inactive. Then \(k\le E\), since its local cubes are matching tables in \(E,F\). If all horizontal-arm pairs share exact \(D\)-coordinate, the pure-free mask of the inactive cube gives \(n=Ea_E+Fa_F\). An actual \(E\)-arm label contains at most \(EF\) points because its exact \(D\) coordinate is fixed, and the absent pure \(F^2\) mark gives \((F-1)a_F\le EF\). Hence \(n\le EF(E+F/(F-1))<EFD\), impossible. Otherwise some actual horizontal comparison differs in top \(D\). The top-\((E,F)\) tables of all lowest \(D\)-slices again have identical mixed contrasts and total \(k\) for each fixed lowest \((e,f)\): this uses relative \(E^2,F^2\) separation and the primitive \(D\) moment. An inactive matching table cannot be allied with an active single line table for \(k>1\) by the additive difference fact. Therefore all slices are inactive and their horizontal matching tables agree. The original \(X\) is now an actual product \(H_0\times V\), where \(V\) contains one transversal graph point per lowest \(D\)-label and \(H_0\subset C_{E^2}\times C_{F^2}\).

For distinct lowest \(D\)-labels of source points the factor from \(V\) at full \(D^2\) comparison is nonzero, so their exact horizontal row spaces on \(H_0\) are orthogonal. At each fixed exact source \(D\)-coordinate the horizontal characters are orthogonal. Write \(r_j\) for the dimension of the span belonging to lowest-source label \(j\); then \(\sum_j r_j\le|H_0|\), and each of the \(D\) top slots over \(j\) has at most \(r_j\) actual points. Since \(|Y|=D|H_0|\), every slot saturates, each gives an orthogonal basis of the corresponding span, and the spans exhaust the row space. Choose any one slot per lowest label (the empty case has rank zero), and the union of their actual horizontal bases is an ordinary spectrum of \(H_0\). The smaller two-primary theorem gives a tiling of \(H_0\). All these true spectra of the fixed \(H_0\) admit a common complement, by the two-primary common-complement theorem in Section~\ref{sec:common-endpoints}. Pack \(Y\) with this common horizontal complement times the free lowest \(D\)-digit set. A collision either compares distinct lowest source labels or identical exact source \(D\)-coordinates, because the nonzero differences of the complement's vertical factor have different lowest labels. Both kinds of comparisons occur in some actual assembled horizontal spectrum, hence cannot collide with the common complement. Cardinality yields the old tiling; \(X\) tiles as a product.

\subsection{One point in each retained cube}
If \(k=1\), the actual data already tiles with all three free top digits. Each vertical layer has the product graph structure above. If both horizontal graphs are independent of the lowest vertical label, use the unsheared complement consisting of all lowest digits for \(Y\). Otherwise choose an actually varying graph, say the \(E\)-graph; let the complement run over all lowest labels \((e,f,\delta)\) and put \(D e\) into its top \(D\)-coordinate. Two distinct complement members with different lowest \(D\) labels yield a full \(D^2\) comparison. Relative separation isolates the only actual top \(D\) tag in each vertical slice; its product of transversal horizontal graph moments at the full or trivial horizontal orders is nonzero. If lowest \(D\) is unchanged and lowest \(E\) unchanged, the shear vanishes, and a nontrivial full \(F^2\) comparison has nonzero moment because its fixed lowest-prefix count is \(ED\) not divisible by \(F\). If the lowest \(E\) changes, so does the shear, and a hypothetical order-\(D\) zero (with full \(E^2\), perhaps full \(F^2\)) would make the individual horizontal moments equal across all lowest \(D\)-labels. Relative \(E^2\) separation, and \(F^2\) separation if active, makes the corresponding root factors at fixed horizontal lowest labels equal across the vertical slices. If only \(E\) is active, the other graph contributes its constant size instead. Equality of products of coprime-prime roots forces equality of the \(E\) graph at every lowest \(E\)-label, contrary to its actual variation. With independent horizontal graphs and no shear the same nonzero transversal moments suffice. Thus the indicated complement packs against \(Y\); its cardinality gives a tiling.

\subsection{The binary odd-cardinality alternative}
Here \(E=2\) and \(n=D^2F\). The two-group actual cyclic residue supplies pure top \(D\) and \(F\) comparisons. The full \(D^2\) comparison was obtained on \(Y\) at the start of the section. Thus \(X\) has both pure \(D\) zeros, so every exact \(D\)-coordinate has exactly \(F\) points. Its pure order \(F\) zero also holds.

An actual \(D\)-arm point compared with a residual point of different top \(F\) (such a point exists by the surjective cyclic geometry) yields a zero of \(X\) with orders \(F,D^2\), and possibly a binary component. Points in the opposite residual boxes supply a zero with orders \(F,D\), again possibly with a binary component. Take independent Galois conjugates and reduce these exact cyclotomic integer identities modulo a prime above 2. All binary roots map to 1, while odd prime-power roots retain their exact orders (because the polynomial of odd-order roots is separable in characteristic 2). Thus for every nontrivial \(F\) character and every \(D\)-character, including trivial by the pure \(F\) zero, the corresponding weighted incidence moment is zero in that residue field. Fourier inversion over the odd-order group in the residue field makes the counts over all lowest \(F\) labels at each exact \(D\) coordinate equal modulo 2. Their total is \(F\), an odd integer, so each count is odd and positive, and their total forces every count to be one. The original \(X\) is therefore a graph of an exact binary label and a top \(F\)-tag over every pair \((f,z)\) of lowest \(F\) and exact \(D\) labels. It tiles with all binary shifts and all top \(F\)-shifts.

Write its top \(F\)-tag as \(g(f,z)\). For \(Y\) choose the complement consisting of all binary shifts, all lowest \(F\)-labels \(f\), and vertical coordinate \(\psi(f)\). If \(g\) varies over the top \(D\)-tag at some fixed lowest \(D\) and \(F\), take \(\psi(f)=f\) as lowest \(D\)-shift (\(F<D\)). A complement difference with distinct \(f\) has full \(F^2,D^2\) orders. Relative separation fixes every lowest \(F,D\) combination of the original graph; the primitive \(D\) coefficients are single binary phases times primitive \(F\)-root factors with the actual top \(F\)-tags. They cannot be constant at the witnessed varying \(g\), by coprimality of the orders. Thus there is no zero at any such difference.

If \(g\) is constant over top \(D\) in each fixed lowest bin but varies across lowest \(D\) for some \(f\), take \(\psi(f)=Df\). Relative \(F^2\) separation fixes the actual lowest \(F\); the primitive \(D\) coefficients are then primitive \(F\)-root factors times sums of \(D\) binary roots over actual fibres. These sums are nonzero because \(D\) is odd. Equality of coefficients at two different \(g\)-values would put a nontrivial \(F\)-root in a binary cyclotomic field, impossible. Finally if \(g\) depends only on \(f\), take \(\psi=0\); relative \(F^2\) isolates a common primitive \(F\)-root factor times a sum of \(D^2\) binary roots, again nonzero. A complement difference with the same \(f\) and nontrivial binary component likewise cannot be a zero because \(n\) is odd. This excludes every nontrivial complement difference from the zero set of \(X\), so the original \(Y\) packs and the cardinality fills the group.

This closes the nonempty-residual-centre branch, including the binary exception, without invoking a weighted-to-ordinary spectrum assertion.

%% file: sections/09-peeled.tex
\section{The fully peeled centre}\label{sec:peeled}
We are left with a positive actual centre of \(Y\), entirely partitioned into disjoint literal complete top lines, while \(X\) has a full comparison and no pure top comparison. Absorb the centre columns into their respective prime-arm projections, writing \(Q_A,Q_B,Q_C\) for these genuine orthogonal projections of sum identity and \(z_D\) for the number of actual centre points assigned to direction \(D\). As before every \(Q_D\) preserves its own lowest partition. All offblocks between cubes changing at least two retained coordinates are zero. The centre columns are constant on each actual cube, not just after an average over cubes.

\subsection{Local projection and mode constraints}
At a cube \(S\), write \(V_D(S)\) for the functions on its actual rows that depend only on top \(D\). Any incoming edge along lowest \(D\) has two eligible opposite blocks; its incoming range belongs to \(V_E(S)\cap V_F(S)\), for the other axes \(E,F\). Moreover the local block \(Q_D[S,S]\) annihilates that range: in the product of \(Q_D\) with one eligible other projection between the endpoints of such an edge, the sole possible intermediate cube is the endpoint on which the local block acts. This follows because \(Q_D\) cannot change its own lowest coordinate and any nonzero block changes at most one coordinate. As the two projections are orthogonal, the product of the local block with the incoming edge is zero. Products across two distinct incoming directions also imply orthogonality of their ranges (the unique corner is the only possible intermediate).

If a triple top comparison exists, all nontrivial cubes are matchings on all three axes. The full star mask gives positive uniform per-label arm counts \(a_D\) with \(n=\sum_D Da_D\). The actual local block on a matching cube has form
\[
 Q_D[S,S]=\frac{Da_D}{n}I+\frac{z_D-a_D}{n}J.
\]
Its kernel is contained in the constants since its zero-sum eigenvalue is \(Da_D/n>0\). Hence every incoming edge has constant range by the own-edge annihilation just proved. A zero-sum vector of any nontrivial matching cube then gives an eigenvector of the actual projection with eigenvalue strictly between zero and one, a contradiction.

If all three pair types occur, the pure-free mask gives \(D a_D=n/2\) on each axis and positive \(|Y_0|=n(1/A+1/B+1/C-1)/2\). Therefore the primes are \(2,3,5\) and \(|Y_0|=n/60\). The exact-two-differences geometry has cube size at most four (as in Section~\ref{sec:residual}), and a nonplanar cube of three points has two equal top labels and one other label in each axis. Its spaces \(V_E\cap V_F\) consist only of constants, because the two different equal-label pairings connect all three rows. Let \(w=(1,1,-2)/\sqrt6\), ordering the two equal top-\(D\) points first. On this cube the local projection is \(\tfrac12 H_D+\beta J\), where \(H_D\) indicates equality of top \(D\). Since there is no offcube action on \(w\), we have \(\langle w,Q_Dw\rangle=2/3\) but \(\|Q_Dw\|^2=1/2\), contradicting the projection equation. A nonplanar four-point cube has three distinct partitions into pairs (the crossed-corner tetrahedron), again with pairwise function intersections consisting only of constants. On its constants the local eigenvalue is \(1-2/D+4z_D/n\). Since \(n\le120\), the positive fully peeled centre has size at most two, so it consists of one binary line and \(z_2=2\). All three constant eigenvalues are positive and strictly less than one (their sum is one). Own-edge annihilation then precludes any outside constant coupling; idempotence on the constants gives a contradiction. Thus every cube has at most three points, so \(n\le90\) and \(|Y_0|=n/60<2\), impossible for a nonempty union of lines. The three-pair-type case is excluded.

There are now at most two global pair types, and every nonsingleton cube is a planar matching on its two active axes. A singleton cannot occur even locally: its own projection scalar is positive on every axis because the actual arms are nonempty; by own-edge annihilation all its incoming edges vanish, and each scalar lies strictly between zero and one, contradicting idempotence. This proof does not require neighboring cubes to be singletons.

For a planar matching cube of size \(k\) with active axes \(E,F\) and inactive axis \(D\), the three local eigenvalues on its constant vector are
\[
 \begin{aligned}\lambda_E&=((E-k)a_E+kz_E)/n,\\
\lambda_F&=((F-k)a_F+kz_F)/n,\\
\lambda_D&=k(|Y_D|+z_D)/n.\end{aligned}
\]
They sum to one; the last is positive and the others are nonnegative since \(k\le\min(E,F)\). If all are positive, sum the own-edge annihilation equation across the actual cube (the local Hermitian compression has constant row sums \(\lambda_i\)). Every eligible opposite edge then annihilates its constant vector in the reverse direction. Edges changing two coordinates are already absent. Thus the constant vector is a global eigenvector of every projection, with eigenvalue strictly between zero and one, impossible. In this argument no local fullness or eigenvalue assumption on any neighboring cube is used. It follows that \(k=\min(E,F)\) and the centre mass assigned to that smaller axis is zero. Constants can couple only along the smaller active axis. Zero-sum vectors can couple only along the inactive axis (or, for an edge to a cube of the other type, to its constants when that axis is its smaller active axis): the intersection of the two eligible top-function spaces on a matching cube is constant whenever one of the spaces is its fixed inactive coordinate.

\subsection{One global pair type}\label{sec:one-pair-peeled}
Suppose exactly one pair type \(EF\) occurs globally, with \(E<F\); the third prime \(D\) need not be larger than either. Every occupied retained cube is now an actual complete \(E\)-top matching of size \(E\), with distinct \(F\)-top labels and fixed \(D\)-top. Also \(z_E=0\). Constants couple only along lowest \(E\); zero-sum vectors couple only along lowest \(D\), with no constants at the opposite endpoints of these latter edges (all cubes have the same type). These two subspaces reduce all three projections.

Let \(S\subset C_E\times C_F\) be the actual set of occupied lowest horizontal pairs. At every fixed real noncentral source \(E\)-label \(s\), its Fourier columns have inside each data cube exactly the \(s\)-th native \(E\)-top Fourier mode. This mode has a one-dimensional space since the data has all \(E\) labels, and is orthogonal to the modes of all other source \(E\)-labels. Thus multiplying the aggregate projected block by the local rank-one mode projection isolates the individual source-tag block even before assuming anything about the other endpoint. The individual actual tag projection preserves each real lowest-\(D\) line indexed by \(S\). On such a line of length \(m_\lambda\), the range of that mode is generated by the actual distinct source top-\(D\) character labels at this fixed source tag; all horizontal lower phase factors are constant on the line and the data top-\(D\) tag is invisible to the source lowest \(D=0\). If their number is \(d_s\), the prime Fourier minor theorem gives rank \(\min(m_\lambda,d_s)\). On the other hand the exact diagonal of this individual projection is \(E a_E/n\) on the mode. It follows that
\[
 d_s=m_\lambda E a_E/n<m_\lambda ,
\]
where strictness follows from \(n=E a_E+F a_F\) given by the actual mixed comparison. Thus every real line has the same length \(m\). Because the actual weighted character matrix of a line has independent columns after merging identical character labels, its column Gram is the identity (its row Gram is a projection and its rank equals its number of columns). If \(d_s\ge2\), two of these distinct columns give a genuine primitive \(D\) zero of the ordinary unweighted set of lowest labels on that line, forcing the line to have all \(D\) labels. Otherwise \(m<D\) entails \(d_s=1\) for every actual noncentral source tag. This argument preserves exact rank, not merely a formal dimension budget.

Put \(L=|S|\), so \(n=EmL\), \(a_E=Ld_s\). For a fixed noncentral \(E\)-label \(s\) and fixed occupied source top \(D\)-tag \(\tau\), the source points there have lowest triple \((s,0,0)\) in \((E,F,D)\) notation; projection to their \((E,F)\) top tags is injective. Distinct source points within this slot compare only by top horizontal digits. Their actual Gram is therefore the Gram on \(S\), multiplied by the factor \(Em\). Each such slot contains at most \(L\) points, and the total \(a_E=Ld_s\) forces equality in each slot. Hence \(S\) has an actual ordinary spectrum in \(C_E\times C_F\) of size \(L\). This last inference is valid in the nonfull case too, and will be used with the actual compiled squarefree two-primary endpoint below.

\paragraph{The nonfull case \(m<D\).}
If any actual \(E,F\) arm comparison in \(Y\) differed in top \(D\), its full \(E^2,F^2\) and order \(D\) zero on \(X\) would separate each actual horizontal lowest line. The resulting primitive \(D\) coefficient sequence has a missing child and at an occupied child equals the primitive mixed \(EF\) moment of the actual matching table in that cube. Such a matching table cannot be additive: it contains a positive entry and a row with a different top \(F\)-label, and neither axis has a full constant-one line. Thus its primitive mixed moment is nonzero. This contradicts coefficient separation with the missing child. All real source points of both horizontal arms therefore share one exact \(D\)-coordinate, of top label \(\tau_0\).

On a real lowest horizontal line the nontrivial \(E\) modes of the actual \(Q_E\) projection are rank-one over the \(m\) cells, with constant vectors after the common \(\tau_0\) phase gauge. Hence between two different actual cubes the zero-sum block of \(Q_F=I-Q_E-Q_D\) is \(-Q/m\), with \(Q=I-J/E\). On the other hand the raw \(F\)-arm block is \((Fa_F/n)M-(a_F/n)J\), where \(M_{ij}=1\) when the actual two cubes have equal top \(F\)-tags at their respective native \(E\) positions \(i,j\), and zero otherwise. It is a partial permutation matrix. All centre contributions vanish on zero-sums. Since \(Ea_E/n=1/m\) and \(n=Ea_E+Fa_F\), compression gives
\[
 Q M Q=-Q/(m-1).
\]
The same source comparison at common exact \(D\) has full \(E^2F^2\) moment zero on \(X\). In any actual line the sum of all \(m\) true top matching tables is additive, and every row has the same total \(m\) (all \(E\)-top labels occur in each cube). Thus all rows are identical. Each used column has total a positive multiple of \(E\), but at most \(m\) because every cube is top-\(F\) injective. Hence \(m\ge E\). For \(E\ge3\), apply the compressed identity to the difference of two coordinate vectors and take the difference of one of those output coordinates with a third. The left side is an integer (the final constant component cancels) while the right is \(-1/(m-1)\). This is impossible since \(m\ge E\ge3\). Thus \(E=2\), where the analogous two-coordinate difference gives \(-2/(m-1)\in\Z\), so \(m=2\) or \(3\). The remaining arithmetic and projection lift below use the exact parity and odd spectator proof of the final formal batch.

We will use the following small endpoint, stated with its elementary proof so that the cardinal inference does not presuppose divisibility by the ambient group order.

\begin{lemma}[Squarefree two-primary endpoint]\label{lem:sfendpoint}
A nonempty true pair in \(C_E\times C_F\), \(E<F\), has size in \(\{1,E,F,EF\}\); both shores tile. A shore of size \(F\) is a graph over all \(F\)-labels, and a shore of size \(E\) is a graph over all \(E\)-labels.
\end{lemma}
\begin{proof}
If the source has both pure comparison types, the opposing pure zeros imply both primes divide the cardinal and hence it is \(EF\). If it has only the pure \(E\) type, its projection to \(E\) is injective, so its cardinal is at most \(E\), while \(E\) divides it; the opposite shore has every \(E\)-label once. Mirror for type \(F\). If neither pure type occurs and the cardinal exceeds one, both projections of the source are injective, giving size at most \(E\). An actual mixed comparison makes the opposite \(0,1\) table additive, hence a union of full rows or columns (a pair of distinct rows differs by a nonzero constant and makes every row constant; identical rows give a union of columns). Its positive size is a multiple of \(E\) or \(F\), so is \(E\); it is then one full \(E\)-column. Reversing the pair proves the claims for each shore. Such graphs tile with the whole complementary axis, and the extreme cases are immediate.
\end{proof}

From \(a_E=L\) in the nonfull case the mixed mask gives \(F a_F=2(m-1)L\). As \(F\) is odd and \(m=2,3\), \(F\mid L\), so \(L=F\) or \(2F\) by Lemma~\ref{lem:sfendpoint}; hence \(a_F\in\{2(m-1),4(m-1)\}\), never divisible by \(F\). Choose any fixed noncentral lowest \(F\)-source coordinate; its actual arm cube has the common top \(D\) label \(\tau_0\). The full comparison on \(X\) yields primitive top triple zero at that actual cube, and therefore the top \((E,F)\) indicator is additive (the \(D\)-phase is one common nonzero scalar). Its size is \(a_F\). If it had no literal full \(E\)-line, its additive \(0,1\) shape would be a union of complete \(F\)-lines, contradicting \(F\nmid a_F\). There is therefore an actual pure \(E\)-top comparison on \(Y\), making the original lowest \(E\) marginal of \(X\) uniform. Each occupied \((E,F)\) lowest pair contributes \(Em\) points; because \(E=2\), equal lowest marginals force \(L\) even, hence \(L=2F\). This yields \(n=4mF\), with \(D\nmid n\) since \(m\in\{2,3\}\), \(m<D\), and \(D\ne F,E\). The parity assertion has been obtained before applying the odd spectator receiver, not from a conditional endpoint.

\begin{lemma}[Odd absent-prime deletion]\label{lem:odd-spectator}
In a true spectral pair of size \(n\) on \(C_{t^a}\times H\), with \(t\) odd prime, coprime \(H\), and \(t\nmid n\), one can erase the entire \(t\)-axis keeping both projected sets injective and the ordinary spectral pair on \(H\).
\end{lemma}
\begin{proof}
It suffices to erase a reflected digit pair, lowest on the data and highest on the source, then iterate. Fix the actual source prefix \(v\) modulo \(t^{a-1}\). Its column projection \(Q_v\) preserves the lowest-data-digit partition by relative full \(t^a\) separation. Split its columns by their last digit \(j\), and remove the common row phase for \(v\) and the row phase \(\zeta_t^{ij}\) for lowest data label \(i\). The resulting true projections \(K_j=A_j+B\) have separate block-diagonal parts \(A_j\) on the data lowest labels, and the \emph{same} off-diagonal part \(B\) for each \(j\): across two differing lowest labels the relative primitive coefficient equation gives equality of the exact source last-digit subtotals after these phases are removed. After the common \(v\)-gauge, \(Q_v\) is still block-diagonal, \(\sum_j A_j=Q_v\), and \(Q_vK_j=K_jQ_v=K_j\) since each actual original column subspace is contained in its source parent and the \(j\)-gauge commutes with the parent. Hence \(Q_vB=BQ_v=B\).
Summing the off-diagonal parts of \(K_j^2=K_j\) yields
\[
 t(B^2)_{\mathrm{off}}=(t-2)B.
\]
All entries of \(B\) are integral at primes above \(t\) after inverting \(n\) (their unphased subtotals lie in the coprime cyclotomic integer ring divided by \(n\)). Since \(t\nmid n(t-2)\), the identity forces successively valuation at least one, then at least three, and so on without bound; hence \(B=0\). This is the true ordinary specialization of the reflected middle-digit projection identity, with lowest data digit deleted.

Now write data coordinates as \(i+t w\), source as \(v+t^{a-1}j\). After deletion use \(w,v\) in \(C_{t^{a-1}}\). For each pair of indexed data rows sharing \(i\), the new row comparison agrees with the old one. For two rows of different \(i\), the contribution from each separate actual \((v,j)\) subtotal is zero because \(B=0\) on that source prefix; multiplying by the new common phase leaves it zero. Thus the compressed square Fourier table is still orthogonal on all the original row and column indices. This forces both compressed lists injective. The same-size argument iterates until the axis is trivial.
\end{proof}

Apply Lemma~\ref{lem:odd-spectator} twice to \(D^2\); the two actual horizontal projections form a true two-primary pair. The already established smaller-square endpoint can be applied by embedding this pair with trivial \(D\)-coordinate into \(C_{E^2}\times C_{F^2}\times C_D\). A tiling in this embedded group supplies a horizontal complement by taking the complement slice at \(D=0\). Then on the original unprojected shores the horizontal quotient is injective, and the full inverse image of that complement tiles the original group. This closes the nonfull case, with no CM assumption on the original pair.

\paragraph{The full case \(m=D\).}
The actual lowest support is \(S\times C_D\). Use any low-digit complement of \(S\) from Lemma~\ref{lem:sfendpoint}, with arbitrary top \(F,D\) shifts and no top \(E\) increment. A target's lowest horizontal labels have a unique \(S\)-decomposition; the corresponding actual low-coordinate carries specify the needed top \(E\)-label and thereby the unique data point in that cube. The remaining top coordinates are corrected by the free shifts. Thus original \(X\) tiles. We handle \(Y\) by its actual four cardinal options for \(L\).

If \(L=1\) or \(E\), \(F\nmid n=EDL\) and the odd spectator deletion of \(F\) just proved closes both shores after rotating coordinates.

If \(L=EF\), \(S\) is the whole low horizontal grid and \(n=E^2FD\). Pack \(Y\) with free lowest \(F,D\) shifts and zero \(E\) shift. At a nonzero pure full \(F^2\) or \(D^2\) comparison the fixed lowest-prefix counts of \(X\) are respectively \(E^2D\) and \(E^2F\), excluding a zero by prime divisibility. At a comparison changing both lowest labels, relative \(F^2,D^2\) fixes \((f,d)\). Let \(M(j,k)\) count actual points in this bin by their top \(F,D\) tags. Each of the \(E\) real lowest \(E\) labels contributes \(E\) points with distinct \(F\)-tops and one common top \(D\)-tag. If the mixed primitive moment vanished, \(M\) would be additive by Galois and Fourier inversion. Its integer column-total differences would then be divisible by \(F\). These totals are \(E c_k\), where \(\sum_k c_k=E\); therefore \(F\mid c_k-c_{k'}\). Since \(E<F\) they must all be equal, impossible since \(D\nmid E\). Thus the explicit complement packs, and its cardinality fills the group. This is the integer table argument used in the final formalization; it requires neither an ordering between \(E,D\) nor an algebraic norm estimate.

Finally if \(L=F\), \(S\) is the graph \(u=e(f)\), with all lowest \(F\)-labels present. At each \((e(f),f,d)\), the data cube of size \(E\) has full \(E\)-top labels, injective \(F\)-top labels, and fixed top \(D\)-label \(z(f,d)\in C_D\). Let the proposed complement of \(Y\) consist of
\[
 (Et,\ f+F\phi(t,d),\ d),\qquad
 0\le t<E,\ 0\le f<F,\ 0\le d<D,
\]
where \(\phi(t,d)=t\pmod F\) if the actual graph \(e\) is nonconstant, and \(\phi=0\) otherwise. The complement is injectively indexed by \((t,f,d)\) and has size \(EFD\). For a difference let \(s=t-t'\bmod E\), \(b=f-f'\), \(h=d-d'\), and \(k=\phi(t,d)-\phi(t',d')\bmod F\).
\begin{itemize}
\item If \(b\ne0,h\ne0\), the full \(F^2,D^2\) comparison separates actual lowest \((f,d)\), leaving \(E<F\) distinct primitive \(F\)-roots times common phases; nonzero.
\item If \(b\ne0,h=0\), relative \(F^2\) fixes lowest \(f\), the \(E\)-phase is common, and the remaining \(ED\) many \(F\)-roots cannot vanish because \(F\nmid ED\).
\item If \(b=0,h\ne0\), the relative \(D^2\) coefficient at an actual lowest \(d\) is \(E\sum_{f}\zeta_E^{s e(f)}\zeta_F^{k f}\zeta_D^{h z(f,d)}\). For \(k\ne0\), primitive \(F\) cancellation would make all coefficients equal, forcing \(\zeta_E^{s e(f)}\) constant by coprimality of the \(E,D\) root orders. But \(\phi=t\) here implies \(s\ne0\) and nonconstant \(e\). If \(k=0\), either \(s=0\) (injectivity of the shear) or \(e\) is constant. The \(E\)-factor is common and the \(F\) many \(D\)-roots cannot vanish.
\item If \(b=h=0\), then \(s\ne0\). With nonconstant \(e\), the shear has \(k\ne0\) and the same primitive \(F\) coefficient equality would force \(e\) constant. Otherwise the shear vanishes and the common \(E\)-factor gives a nonzero moment.
\end{itemize}
Every offzero complement difference avoids the actual zero set of \(X\), proving the tiling of \(Y\) by cardinality. This completes the single-global-pair case.

\subsection{Two global pair types}
Suppose the two types are \(AB\) and \(AC\), with common axis \(A\). Each actual cube is a matching of size the smaller prime in its type, with all top labels of that smaller prime. We first give the actual block constraint which separates the two types without any inequality on the three primes.

A nonzero cross-type edge along lowest \(B\), between an \(AB\)-cube and an \(AC\)-cube, would map the latter's zero-sum space to the former's constant space; it requires \(B<A\). Indeed the allowed directions of a constant are exactly the smaller active axis and those of a zero-sum vector exactly the inactive axis, so the two types have no possible common constant direction or common inactive direction. The only eligible opposite offblocks of the projections on such a \(B\)-edge are \(Q_A,Q_C\). The \(C\)-arm block (including any absorbed centre contribution) is constant over the actual rows of the \(AB\)-cube, which have fixed top \(C\)-tag; the other two source lowest labels of the \(C\)-arm are zero. The raw \(A\)-arm moment is a polynomial in the \(A\)-top comparison phase with no constant coefficient, its coefficients in the coprime \(B\)-field and independent of actual within-cube top choices. Its centre contribution is also independent of top \(A\)-labels. For an actual pair with distinct top \(A\)-labels, the opposite projection identity and coprime field intersection make that raw polynomial value lie in the coefficient field. Such a pair exists because \(A\)-labels inject within every cube and each cube has at least two points. Primitive cyclotomy forces all nonzero-index coefficients equal. Hence the whole \(Q_A\) offblock has one constant on the positions of unequal \(A\)-top labels and another on positions of equal labels. If the palettes are disjoint the block is constant; if they share a label, compare two rows in the same column, one matching that label and another not. Row constancy of the opposing \(Q_C\) makes the two constants equal. In either case the zero-sum endpoint forces the constant block to vanish. The \(C\)-edge mirrors this proof. Thus all cross-type edges are zero.

We also need a same-type mode isolation. In cubes of one type \(EF\), \(E<F\), any nonzero zero-sum edge is along its inactive lowest \(D\) coordinate, and the eligible projections along \(E,F\) are opposite. Their raw star Fourier sums have respective primitive \(E,F\)-top factors with coefficients in the coprime \(D\)-field, plus a centre constant. If there is a pair changing both top labels across the two cubes, prime-field separation makes the respective noncentral coefficient vectors constant. A pair matching one top label but not the other would then force the corresponding coefficient to be zero (the two equations differ by the prime times that coefficient), making its offblock constant and hence zero on the zero-sum space. Thus any nonzero edge in this situation requires that every matching of the complete \(E\)-top tags also match the \(F\)-top tags. In particular the full actual matching profiles agree. For \(E\ge3\) a pair changing both always exists by avoiding at most two forbidden columns. For \(E=2\), if no such pair exists, the two unordered \(F\)-palettes must be identical with the opposite assignment of \(E\)-labels: compare each row to the other \(E\)-column. Consequently the edge remains in a fixed actual profile class, with the harmless unordered palette class when the smaller prime is binary.

Now individual noncentral source \(E\)-tag projections preserve each fixed profile line of these cubes, by applying the rank-one top-\(E\) mode projector on the endpoint where all \(E\)-tags occur. This also kills the aggregate cross-type edges for each individual tag; it does not assume that the other endpoint is full in \(E\). On a real such line of length \(m_D\), the rank is \(d_D(s)=m_D E a_E/n\) and equals the number of actual distinct source top-\(D\) labels at that tag, by prime Fourier minors and the strict inequality of the diagonal eigenvalue below one. As in the one-type proof, if \(d_D(s)\ge2\), ordinary column orthogonality on the actual unweighted line implies its full length is \(D\). All these rank calculations use true physical rows or actual native mode vectors.

\paragraph{The common smallest prime.}
Let \(A<B,C\). Both cube types have size \(A\), and \(z_A=0\). Their zero-sum mode lines run along lowest \(C\) for type \(AB\) and lowest \(B\) for type \(AC\). For each actual source noncentral \(A\)-tag \(s\) they have ranks
\[
 d_C(s)=m_C\alpha,\qquad d_B(s)=m_B\alpha,
 \qquad \alpha=A a_A/n\in(0,1).
\]
If both ranks are at least two, the full actual lines give \(\alpha=d_C(s)/C=d_B(s)/B\), impossible because these are proper positive fractions with distinct prime denominators. If just one rank is at least two, that prime equals the product of the other line length and this rank, again impossible with both factors at least two. Therefore both ranks are one, with equal line length \(m\), \(2\le m\le\min(B,C)\). Every noncentral source \(A\)-tag occupies just one exact top coordinate on each foreign axis. Relative primitive triple separation from an actual full data comparison now makes the actual top \(A\) support of that source cube a complete line; hence \(a_A=A\). In particular \(n=A^2 m\). The two true mixed masks give
\[
 B a_B=C a_C=A^2(m-1).
\]
As \(B,C\) are coprime to \(A\), this implies \(BC\mid m-1\), contrary to \(2\le m\le\min(B,C)\).

\paragraph{The common largest prime.}
Let \(B<C<A\), relabeling the other two as needed. The \(AB\)-cubes have size \(B\), the \(AC\)-cubes size \(C\), and the whole positive centre consists of \(A\)-lines (\(z_B=z_C=0\)). Cross-type coupling is absent by the argument above. Apply the same-type line rank computation with the actual source \(B\) modes on \(AB\)-cubes and \(C\) modes on \(AC\)-cubes. The two true mixed mask equations identify
\[
 \beta=B a_B/n=C a_C/n\in(0,1),
\]
so the ranks are \(m_C\beta\) and \(m_B\beta\). The same distinct-prime argument forces both ranks to be one. Thus each actual source noncentral \(B\)-label has one exact \(C\)-coordinate and at most \(AB\) points.

Every projection preserves the original lowest \(A\)-partition: neither constant nor zero-sum coupling on either type has this direction, and cross-type edges have been excluded. The original actual \(A\)-line centre makes the data's lowest \(A\)-marginal uniform. The true projection \(Q_B\) consists only of the literal \(B\)-arm (no absorbed centre there); its rank on any such lowest-\(A\)-part is the integer trace \((B-1)a_B/A\). Hence \(A\mid a_B\), as \(A>B-1\); the two mask equations also give \(C\mid a_B\). This requires \(a_B\ge AC>AB\), a contradiction. This proof does not require the two top-\(A\) palettes to be disjoint or impose \(A<B+C\).

\paragraph{The common middle prime.}
Let \(B<A<C\). The cube sizes of the two types are \(B,A\), so \(z_B=z_A=0\) and the whole positive centre consists of actual \(C\)-lines. The same-type true line projections, now for source \(B\)-modes on \(AB\)-cubes and source \(A\)-modes on \(AC\)-cubes, give
\[
 d_C(s)=m_C\beta,\qquad d_B(t)=m_B(1-\beta),\qquad
 \beta=B a_B/n=C a_C/n\in(0,1).
\]
Both ranks cannot be at least two: their proper fractions then have distinct prime denominators \(C,B\) but sum to one, which is impossible. If \(d_C\ge2\) and \(d_B=1\), we have \(d_C/C=1-1/m_B\), implying \(C\mid m_B\le B<C\). If both ranks are one, then \(1/m_C+1/m_B=1\), forcing \(m_C=m_B=2\) and \(\beta=1/2\). If \(d_C=1\) and \(d_B\ge2\), then \(1/m_C+d_B/B=1\), hence \(m_C\mid B\); as \(m_C\ge2\) this gives \(m_C=B\), \(\beta=1/B\). These deductions require only actual chosen lines of each type and actual source tag ranks.

The centre cardinality is determined by the two mixed-mask identities:
\[
 \frac{z_C}{n}=\frac{1-\beta}{A}+\frac{\beta}{B}
                 +\frac{\beta}{C}-\beta .
\]
For \(\beta=1/2\) positivity requires \(1/A+1/B+1/C>1\), so \((B,A,C)=(2,3,5)\), with \(z_C=n/60\). But each occupied cube has size at most \(A\), so \(n\le A^2BC=90\); a positive centre made of \(C\)-lines has at least \(C=5\) points, contradiction. For \(\beta=1/B\) with \(B\ge3\), use \(A\ge B+2,C\ge B+4\). The displayed ratio is bounded above by
\[
 \frac1B\left(\frac{B-1}{B+2}+\frac1B+\frac1{B+4}-1\right)<0
\]
since \(1/B+1/(B+4)<3/(B+2)\) for \(B\ge3\). This contradicts positivity. If \(B=2\), it is the earlier case \(\beta=1/2\). Thus the common-middle branch is impossible too.

We have excluded all two-type possibilities, as well as the triple and three-type possibilities. The one-type branch gives original tiling. Together with Section~\ref{sec:residual}, Section~\ref{sec:onefull}, and the full-comparison analysis this exhausts the square-level comparison tree, subject only to the explicit smaller common-complement proofs in the next section.

%% file: sections/10-endpoints.tex
\section{Common complements in the smaller groups}\label{sec:common-endpoints}
We now give the common-complement input used by the comparison tree in Section~\ref{sec:endpoints}. We use the previously established squarefree-third-axis ordinary Fuglede theorem \cite{SmallPack}, together with tile CM necessity, only to know that actual smaller shores are CM. The additional common-complement assertion is not a consequence of individual tiling alone.

\subsection{Canonical CM digit boxes and the two-primary receiver}
Write a marked pure conductor \(s^d\) as the selected physical digit of depth \(d\) (numbering from one on the data side). The complementary digit box has free physical digits precisely at the unselected depths, independently in every axis. Its Fourier mask vanishes whenever any active component has unselected order exponent, whereas the CM mask vanishes at every nonempty tuple of selected orders. Thus the product of the two masks vanishes at every nonidentity character; by T1 their cardinalities multiply to the group order. Fourier inversion proves their unique translational tiling. The same assertion holds for all independent unit dilates of this complement (the Fourier zero orders are unchanged). Consequently any distinct points of the CM set differ first in a selected depth on at least one varying axis: otherwise choose a suitable independent unit dilation of the complement whose difference equals that actual difference. Indeed the complement has a difference of each order arising from its free digits, and a unit can send this to any difference of the same order. This would violate packing. In particular the selected-digit tuple is injective and by T1 exhausts all selected codes.

We need the corresponding zero-order statement for two-primary CM sets. The following stronger weighted-layer lemma is useful in the binary endpoint. It proves precisely the condition used, not a universal theorem about arbitrary weights.

\begin{lemma}[Common CM layers]\label{lem:cm-layer}
Let \(H=C_{q^b}\times C_{r^c}\) for distinct primes, and \(A_1,\ldots,A_P\) be CM sets with identical selected lists and cardinal \(K\). The integer weight \(\mu=\sum_{j=1}^P1_{A_j}\) cannot vanish at a mixed conductor \(q^h r^k\) where \(h,k\) are both unselected, unless \(P\in q\Z_{\ge0}+r\Z_{\ge0}\). If \(P\) is outside that semigroup and coprime to \(qr\), the pure marks stay exact and every \(K\)-point set of orthogonal rows against \(\mu\) is CM with reflected selected lists and common canonical complement.
\end{lemma}
\begin{proof}
Fix any one earlier selected-digit context on both axes (selected depths strictly smaller than \(h,k\)). Each layer has mass \(T_qT_r\) in that context, where \(T_q=q^{\#\{d>h:d\text{ selected}\}}\) and \(T_r=r^{\#\{d>k:d\text{ selected}\}}\), by the selected-code bijection. Its literal prefix support through \(h,k\) is coordinate-intersecting: two prefixes differing in both would give a real difference first occurring at unselected depths on both axes, as the earlier selected digits are fixed. Hence this support lies in a coordinate line. In a fixed \(r\)-prefix layer the counts at each \(q\)-prefix are multiples of \(T_q\): fixing all selected \(q\) digits and varying the later selected \(r\) digits, or the reverse, shows the counts occur in equal selected-code fibres. More explicitly, for fixed \(q\)-prefix the earlier \(q\) code is fixed and all possible later \(q\) code values occur uniformly for each fixed full \(r\) code, since its actual \(r\) word is fixed and any change of the earlier unselected \(q\)-prefix with later selected values would violate difference separation. Thus in the context the aggregate nonnegative prefix-count table has form \(M=T_q U+T_r V\), with integer nonnegative contributions from the two orientations. Every global row total \(R_i\) is divisible by \(T_q\), and every column total \(C_j\) by \(T_r\) (a layer of the opposite orientation contributes a whole mass \(T_qT_r\) to its fixed coordinate).

A mixed primitive zero makes each native child table in the literal parent pair \((\alpha,\beta)\) of depths \(h-1,k-1\) additive by relative separation. The whole table is in a single earlier selected context; missing rows, columns and full parent blocks are included as zero. For each \(q\)-parent \(\alpha\) choose the child \(i_\alpha\) minimizing its \emph{global} row total in this context; similarly choose the child \(j_\beta\) of each \(r\)-parent minimizing global column total. Let the baseline count \(c_{\alpha\beta}=M_{i_\alpha,j_\beta}=T_q u_{\alpha\beta}+T_r v_{\alpha\beta}\) use its actual nonnegative integer decomposition. The additive block has potentials
\[
 a_{i,\beta}=T_q u_{\alpha\beta}+M_{i,j_\beta}-c_{\alpha\beta},\quad
 b_{\alpha,j}=T_r v_{\alpha\beta}+M_{i_\alpha,j}-c_{\alpha\beta},
\]
with \(M_{ij}=a_{i,\beta}+b_{\alpha,j}\). We do not assume these separate local potentials nonnegative. After summing over \(\beta\),
\[
 A_i=\sum_\beta a_{i,\beta}
     =T_q\sum_\beta u_{\alpha\beta}+(R_i-R_{i_\alpha})/r
\]
is nonnegative and divisible by \(T_q\); the quotient is integral by the additive table identity, and the divisibility uses coprimality with \(r\). Analogously \(B_j=\sum_\alpha b_{\alpha,j}\) is nonnegative and divisible by \(T_r\). Set \(A=\sum_i A_i\), \(B=\sum_j B_j\). For a fixed \(r\)-parent, \(C_j=\sum_i a_{i,\beta}+q B_j\) forces the first sum divisible by \(T_r\); hence \(A\) is divisible by \(T_r\), and analogously \(B\) by \(T_q\). Thus \(A,B\) are nonnegative multiples of \(T_qT_r\). Summing all entries gives \(P T_qT_r=r A+q B\), which proves the semigroup claim.

If \(P\) is coprime to \(qr\), the retained pure marks of \(\mu\) already exhaust its prime-factor budgets. There is therefore no pure unmarked zero and, for \(P\) outside the semigroup, no mixed both-unmarked zero. Every distinct pair of actual orthogonal rows must have some difference order at a selected order of the weight. Its first differing physical depth on that axis is the reflected selected depth \(a_s+1-d\) in the ambient exponent \(a_s\). The reflected selected-code separation gives an actual packing with the complementary (unselected reflected physical) digit box, and the cardinality fills. The resulting CM and exact reflected profile follow from the tiling and the pure marks of that explicit box, using tile CM necessity. This is the receiver needed here.
\end{proof}

In particular with \(P=1\), this proves the ordinary two-primary no-both-unmarked zero statement and shows that every mate of a fixed CM set on two primary axes has exactly its reflected pure lists and one common complement. This applies to the genuinely supplied two-primary spectra used in the earlier branches. Here CM of the fixed two-primary shore is supplied either by the ordinary two-primary theorem \cite{SongWang} or by the squarefree-third-axis smallpack theorem after embedding into a trivial singleton factor as above. No weighted family is used until the next lemma.

\subsection{The common weighted family of size \(qr\)}\label{sec:weighted-family}
The actual formal proof uses the following cardinal-\(qr\) lemma, rather than a conjectural arbitrary-cardinality weighted extension.

\begin{lemma}\label{lem:weighted-qr}
In a two-primary group let \(m\) be a nonnegative rational weight on its dual group, with \(m(0)=1\) and sum \(qr\). Suppose a nonempty family of real \(qr\)-point sets has pairwise orthogonal rows for this common weight. Each member is CM and their pure marks coincide on both axes. Consequently all these sets tile with the same canonical complement.
\end{lemma}
\begin{proof}
The normalized weighted Fourier table is an isometry on the \(qr\) rows. Its origin column has squared norm one, so by the column-projection identity every positive-weight nonorigin frequency is an actual ordinary Fourier zero of every member. Independently average the weight under primary unit Galois transformations; weighted row orthogonality, nonnegativity, cardinal, origin mass and support-zero property all persist. Write \(R_{s^j}\) for the resulting normalized primitive shell character. For a difference whose first differing physical digit is at depth \(L\) (equal coordinates count as beyond the ambient depth), its values are \(1\) if \(j<L\), \(-1/(s-1)\) if \(j=L\), \(0\) if \(j>L\), and the trivial shell is identically one.

If an ordinary integer mask of size \(qr\) has a mixed zero at \((q^i,r^j)\), relative separation makes every corresponding actual native child table nonnegative integer additive. Such a table splits as nonnegative integer full \(q\)- and \(r\)-line weights, by shifting the minimum of one additive potential into the other. Summing gives \(qU+rV=qr\), \(U,V\ge0\) integral, hence all projected lines have one orientation. Thus each supported nonorigin frequency has at least one pure marked component (a full \(q\)-line orientation supplies pure \(q^i\), and likewise for \(r\)), and each prime has at most one mark in a member by its pure-profile budget.

Suppose some member has only one pure mark, say \(q^f\). Every nonorigin supported shell then has this \(q\)-order (a mixed shell with an unmarked order on the other axis must have the corresponding single line orientation). Let \(w\) be its radial \(r\)-marginal, of mass \(qr-1\). The weighted value is
\[
 1+R_{q^f}(\delta_q)\widehat w(\delta_r).
\]
No real comparison can differ earlier than depth \(f\) on \(q\); hence all rows share that lower prefix. The true pure mark gives \(q\) colour groups of size \(r\). Within a group \(\widehat w=-1\), across groups \(\widehat w=q-1\); their \(r\)-coordinates are all distinct. Let \(L\) be the earliest actual \(r\)-branch. Its complete cross-child graph is connected, so not all comparisons there can be within the same group. As the radial value depends only on depth, they are all cross-group, and each group occupies one child there. Any supported \(r^j\) with \(j\ge L\) would give a mixed zero of the single-mark member with all \(q\)-lines, forcing identical \(r\)-prefix histograms through \(j\) in its colour groups; this contradicts their separation. So all supported orders lie below \(L\), where \(\widehat w\) equals its entire mass \(qr-1\), not \(q-1\). Both marks must therefore exist.

If the required mixed zero \(q^f r^g\) for a member with pure marks \(f,g\) is missing, a supported shell \(q^f r^h\) with \(h>g\) would have all \(q\)-lines at the finer \(r\)-prefixes, yielding the missing lower mixed zero; similarly for \(q\)-orders above \(f\). The nonorigin weight thus splits between \(q\)-order \(f\), \(r\)-order below \(g\), and \(r\)-order \(g\), \(q\)-order below \(f\), with masses \(M_Q+M_R=qr-1\). Any real pair differing on both lower prefixes through \(f-1,g-1\) kills both contributions, impossible with origin weight one. Hence one lower prefix is constant throughout, say the \(q\)-prefix. In each occupied \(r\)-parent, a pair differing in both native \(q^f,r^g\) tags would have weighted value
\[
 1-M_Q/(q-1)-M_R/(r-1)<0,
\]
impossible. Thus its native table is coordinate-intersecting. The pure \(r^g\) zero gives equal positive column counts in that occupied parent, so this table lies on one row with equal mass across all columns, forcing the mixed zero. This contradicts its assumed absence. Each member is CM.

To synchronize the marks, consider members with lists \((f,g),(f',g')\). If \(f=f'\), \(g\ne g'\), all nonorigin support has \(q\)-order \(f\), as otherwise an \(r\)-order would have to match both distinct marks. Repeat the earlier common-radial-marginal argument separately for each member. They have fixed lower \(q\)-prefix, colour-group size \(r\), and all actual \(r\) labels distinct. Their earliest \(r\)-branch separates groups. Any supported \(r\)-order at or above that branch except the member's marked order would force identical group histograms, impossible. The selected-code bijection supplies a within-group pair with physical \(r\)-difference depth exactly \(g\) (vary only the selected \(r\) tag); the value is \(-1\), so some supported order must reach depth \(g\). Necessarily the greatest supported \(r\)-order equals \(g\). The weight is fixed, so it also equals \(g'\), a contradiction.

If both marks differ, order the two members so \(f<f'\). Common nonorigin support is contained in the two crossed shells \((f,g'),(f',g)\), with masses \(M_Q,M_R\) summing to \(qr-1\). A pair differing only in the first member's selected \(q\)-tag has actual \(q\)-depth exactly \(f\) and kills the second shell; a zero requires the other factor positive, hence one, so \(M_Q=q-1\). If \(g<g'\), its pair differing only in selected \(r\) tag likewise gives \(M_R=r-1\), impossible by total mass. If \(g>g'\), use the second member's pair differing only in selected \(r\) tag \(g'\); this forces \(M_Q=r-1\), also impossible. Therefore the profiles agree on both axes. Their ordinary canonical complements coincide, as claimed.
\end{proof}

\subsection{Binary singleton: the genuine \(qr\) and \(2qr\) families}
Let \(q,r\) be distinct odd primes and \(G_0=C_{q^2}\times C_{r^2}\times C_2\). For a fixed nonempty \(S\) and any true mate \(Y\), the known smaller theorem \cite{SmallPack} supplies CM of both (by CM necessity). If no mate exists the common-complement assertion is vacuous, so we may fix one to obtain CM of \(S\).

First let \(|S|=2qr\). T1 gives a binary mark and exactly one mark on each odd axis. The actual two binary slices of either shore have size \(qr\). For each required horizontal selected order tuple, the original CM zeros at the tuple with trivial and nontrivial binary component imply, by binary Fourier inversion, the corresponding zero in each real slice. Thus both slices of \(Y\) are ordinary CM with the horizontal pure lists of \(Y\), and the same for \(S\). Fix the actual slice \(S_0\). Its rows are orthogonal against the sum of the two horizontal \(Y\) masks; they have constant binary coordinate, so the binary phase drops out of these true comparisons. Lemma~\ref{lem:cm-layer} with \(P=2\notin q\Z_{\ge0}+r\Z_{\ge0}\) gives that \(S_0\)'s horizontal pure lists coincide with the reflected lists of \(Y\). Since \(S_0\) is fixed, every actual mate's horizontal slices have the same selected lists and hence the same ordinary digitbox complement \(D_H\). Then \(D_H\times\{0\}\) tiles every such \(Y\). This proves the actual equal-size layer and common OR assertions (no full-fibre assumption).

Let instead \(|S|=qr\). Both shores have exactly one mark on each odd axis and no binary mark. Horizontal projection is injective, as a pure binary difference would require a pure binary zero of an odd-sized mate. The horizontal projections are CM; the selected marks on \(S\) are \(e_q,e_r\in\{1,2\}\), those of \(Y\) are \(f_q,f_r\). Distinct projections differ first on a selected physical depth on at least one axis. All selected-code pairs occur exactly once, carrying an actual binary tag. We prove reflection \(f_q=3-e_q,f_r=3-e_r\).

If exactly one profile is mismatched, say \(q\) mismatched and \(r\) reflected, fix its selected \(r\)-tag on \(S\) and vary its \(q\)-tag over \(q\ge3\) possibilities. Two rows share the binary tag. The \(r\) comparison has unselected first difference or is trivial; the selected-code criterion forces the first difference of \(q\) exactly at \(e_q\). Thus both nontrivial horizontal comparison orders on \(Y\) are unmarked, which contradicts the ordinary two-primary zero statement from Lemma~\ref{lem:cm-layer} with \(P=1\).

Both mismatched would mean identical profiles on the two shores. If both marks are LOW (depth one), choose three selected pairs with both coordinates pairwise distinct; two share binary tag, producing horizontal full-square orders, both unmarked on the opposite shore. If both marks are TOP (depth two), the lower \(q\)-offset is a function of the selected \(r\)-word only, and the lower \(r\)-offset a function of the selected \(q\)-word only: comparing rows with one selected tag fixed proves this by the selected-code criterion. At least one function is constant, since otherwise one could select distinct tag pairs changing both lower offsets, a forbidden difference. Fix the other selected tag and vary the selected tag of the constant-offset direction; two actual rows with equal binary tag then give a pure unmarked order on the opposite shore.

In the mixed case rename the axes so \(e_q=f_q=1,e_r=f_r=2\). Each actual projected code has shape
\[
 (i+qF(i,j),\ g(i)+rj).
\]
The lower \(r\)-offset is independent of its own selected \(r\)-tag by the difference criterion. Fix \(i\) in \(S\), vary \(j\), and choose two points with equal binary tag. Their \(r\)-comparison is order \(r\), unmarked on \(Y\). Their \(q\)-top labels must differ (else this is a pure unmarked order); thus the actual horizontal zero of \(Y\) at orders \((q,r)\) follows. Evaluating the above graph on the mate gives, up to primitive units,
\[
 r\sum_{i\in C_q}\zeta_q^{u i}\zeta_r^{v g_Y(i)}=0 .
\]
The primitive \(q\) relation forces all coefficients equal, hence \(g_Y\) constant. Now fix \(j\) in \(Y\) and vary \(i\); two rows share the binary tag and have exact identical \(r\)-coordinates, giving pure full \(q^2\) comparison, unmarked on \(S\). This excludes the mixed case. All profiles reflect exactly and the projected mates have a common digitbox complement depending only on \(S\). Since the projection is injective, its product with \(C_2\) is a common complement for the original mates.

For every other size, at least one of the odd-axis valuations is \(0\) or \(2\), since \(|S|\mid 2q^2r^2\) by the smaller theorem. Uyar's Theorem~B \cite{Uyar} applies with the other odd prime as varying primary, all fully used prime-power factors in its coprime used part and all unused factors in its coprime unused part. Its bound on the unused binary part is at most \(2\), strictly smaller than the odd varying prime. Thus it supplies a common complement in these cardinalities. The actual proof therefore covers the binary singleton completely. The large-horizontal-gap case could also use Uyar's Theorem~C directly, but that condition is not needed for the two exceptional sizes just proved.

\subsection{Odd singleton with the two square primes 2 and 3}
Let \(G_1=C_9\times C_4\times C_t\), where \(t\ge5\) is prime. Use the already established smaller theorem to obtain the actual CM of both shores of every true pair. For \(|S|\mid36t\) other than \(3,6,3t,6t\), the precise Uyar Theorem~B routing is as follows: if the valuation at 3 is 0 or 2, take 2 as the varying prime, putting the fully used or unused factors 9 and \(t\) in the coprime factors. If the valuation at 3 is one and that at 2 is two, take 3 varying with 4 in the used factor. In both cases its bound on the unused binary part is satisfied. If \(|S|\) is 3 or 6, the odd absent-prime erasure of \(t\) preserves actual spectrality on \(C_9\times C_4\), with both projections injective. Its fixed projected shore is CM by the two-primary necessity and known ordinary endpoint, and the two-primary receiver gives the same complement for every projected mate. Lift with the full free \(t\)-axis.

It remains to supply the actual shared horizontal fold at \(|S|=3t\) or \(6t\). Here the pure \(t\) mark is used, the pure 3 mark is a singleton \(e\in\{1,2\}\), and there is either no pure 2 mark or one mark \(f\in\{1,2\}\). Write \(e',f'\) for those of any mate \(Y\). All real \(t\)-slices have size \(3\) or \(6\), with respective CM horizontal lists equal to the original lists of their shore: conditional zeros follow by inversion along all \(t\) characters, since the pure \(t\) mark is selected. We prove these horizontal lists reflect exactly. An important constraint is the following: a pure unmarked horizontal comparison within a fixed \(t\)-slice of \(Y\) is impossible; and a both-unmarked horizontal comparison type cannot occur \emph{both} within a slice and across two different \(t\)-slices. Indeed this latter coincidence gives zeros on \(S\) at the identical two horizontal orders with trivial and all nontrivial \(t\)-characters, by independent Galois conjugation. Inversion in \(t\) would make every actual horizontal CM slice of \(S\) have a both-unmarked mixed zero, forbidden by Lemma~\ref{lem:cm-layer}. We will use only these two constraints.

When \(|S|=6t\), the selected-code pairs of every slice run over all \((i,j)\in C_3\times C_2\). At fixed \(j\) there are three actual rows, and the unselected binary digit takes at most two values. Two different \(i\)'s have the same exact binary coordinate. The selected-code difference criterion forces first difference on 3 at depth \(e'\), giving pure order \(3^{3-e'}\) at trivial other coordinates. Therefore \(e=3-e'\).

When \(|S|=3t\), assume instead for contradiction \(e=e'\). On each actual \(t\)-slice the three selected ternary tags occur, and its exact binary labels must be distinct (otherwise the corresponding same-slice comparison on 3 is pure unmarked). If the common mark is LOW the ternary difference has full order \(9\) for any two unequal ternary tags. If it is TOP, the ternary lower offset is constant within each slice: otherwise a pair with distinct selected top tags would first differ at an unselected lower depth on the sole selected axis. In that case a selected-tag difference gives order 3 within the slice. Among three distinct elements of \(C_4\) both orders 2 and 4 occur as differences. Thus, in a slice, both mixed horizontal types combining the unmarked ternary order with the two binary orders occur. In the LOW case take any two distinct slices; in the TOP case choose two of the at least five slices whose constant ternary lower offsets agree (there are just three possible offsets). There are in these two slices distinct ternary selected tags with unequal exact binary labels: otherwise, for fixed selected tag in the second slice, the two other tags in the first slice would both have its identical binary address, contradicting injectivity. This supplies a cross-slice comparison of one of the two forbidden both-unmarked types. Hence \(e=3-e'\) also for size \(3t\).

For size \(6t\), suppose \(f=f'\), so the binary profile is mismatched. The ternary profiles are already reflected. First take \(f=f'=1\). In each slice index by the actual selected tags \((i,j)\), with \(j\) the binary LOW. If \(e'=1\), fix ternary selected tag \(i=0\); the unselected ternary top tags in the two binary columns must differ, for otherwise the actual binary comparison of order 4 would be pure and unmarked. Thus within each slice one obtains type \((3,4)\), both unmarked on \(S\) (whose ternary mark is TOP). If \(e'=2\), the unselected ternary lower offset at fixed binary selected tag \(j\) is independent of \(i\): the selected-code criterion for two different ternary selected tags and the same binary selected tag forbids earlier ternary difference. For fixed \(i=0\) the two column offsets must differ by the pure binary constraint. In this case one obtains the actual type \((9,4)\), both unmarked; one may take different ternary top tags as well.

In either case, for each slice the two relevant unselected ternary offsets form an ordered pair \((a,b)\) of distinct labels in a three-element set. Among any three slices there exist two distinct slices \(u,v\) with \(a_u\ne b_v\) or \(b_u\ne a_v\). Otherwise, using three indices, all cross equalities force the two values in each slice to agree. Choose the corresponding binary columns and appropriate fixed ternary selected tags (the same tag in the first case, or any chosen differing tags in the second). We obtain a cross-slice comparison of the same both-unmarked type, impossible by the constraint above.

Finally let \(f=f'=2\). Exchange shores if necessary so that the considered mate has \(e'=2\) and the fixed shore \(e=1\). In each mate slice both selected tags are TOP. By the difference criterion the ternary lower offset is a function of just the binary selected tag, and the binary lower offset a function of just the ternary selected tag. At least one function is constant (nonconstancy on both gives a forbidden both-lower first difference). A pure binary order-2 comparison is unmarked on the fixed shore; hence the two ternary lower offsets across binary columns must differ for any fixed ternary top tag. The binary lower offset is therefore constant within each slice. Choose at least three among five slices with equal binary lower offset by pigeonhole. Their ordered pairs of ternary lower offsets are unequal pairs as in the preceding argument. In one slice there is a same-slice comparison of type \((9,2)\), both unmarked, and the cross-slice offset inequality gives that same type across two of the chosen slices (keep ternary top tag fixed). This is impossible. Thus the binary profiles also reflect.

The proof used actual comparisons and actual CM slice tables throughout. For the fixed \(S\), take the horizontal ordinary digitbox spectrum reflected from its horizontal selected lists as a digit set in the group: since each mate’s pure orders have exponents \(3-e\) and, when active, \(3-f\), the common frequency box has free physical digits at depths \(e\) and \(f\), respectively. It depends only on \(S\), and is the canonical ordinary spectrum for every actual mate slice, since each such slice is CM with exactly the reflected lists of \(S\). The two-primary receiver for this fixed common horizontal spectrum supplies one ordinary complement to all those slices; equivalently they have identical reflected pure lists and hence the same canonical digitbox complement. Its product with the singleton \(\{0\}\) on \(C_t\) tiles every actual original mate. This finishes the two exceptional cardinalities and hence the odd-singleton common-complement assertion. The placement \(C_4\times C_9\times C_t\) follows by exchanging the two coordinate factors, preserving both the character pairing and the tiling equation.

We have now proved the common-complement assertions required in Section~\ref{sec:endpoints} for all placements of the prime-order axis: the all-odd and remaining odd-singleton placements use the stated Uyar Theorem~C conditions; the exceptional odds and arbitrary binary singleton use the explicit common family arguments above. Together with the exhaustive comparison tree this completes the forward direction of Theorem~\ref{thm:main}.

%% file: sections/10-formalization.tex
\section{Formal statement and proof correspondence}\label{sec:lean}
The companion Lean~4.35.0 development uses Mathlib. Its theorem is stated for the literal cyclic group, with the standard additive characters and unique translational decompositions. The final declaration, in namespace \texttt{PaqBRC.SquareBatch79C2}, is as follows (the ambient positive-modulus instances are implicit context).
\begin{Verbatim}[commandchars=|\[\],fontsize=\small]
theorem cyclic_spectral_iff_tiles79
    (hp : p.Prime) (hq : q.Prime) (hr : r.Prime)
    (hpq : p |LeanNE[] q) (hpr : p |LeanNE[] r) (hqr : q |LeanNE[] r)
    {X : Finset (ZMod (p ^ 2 * q ^ 2 * r ^ 2))}
    (hX : X.Nonempty) :
    (|LeanExists[] Y : Finset (ZMod (p ^ 2 * q ^ 2 * r ^ 2)),
      Y.Nonempty |LeanAnd[] CRTBridge.IsCyclicSpectralPair X Y) |LeanIff[]
    ReflectDigit.Tiles X
\end{Verbatim}
Here the spectral-pair relation uses actual finite sets of equal cardinality and orthogonality of the columns of the character table, not a user-defined substitute for a spectrum. The tiling predicate asserts a finite complement with existence and uniqueness of the sum representation. CRT conversion changes the pairing by the usual dual-coordinate units, preserving both properties.

The mathematical comparison tree in the paper corresponds to the following proof modules. The module names identify the final receivers; the intermediate arithmetic, relative cyclotomic, finite Fourier and projection infrastructure is in their actual imports.
\begin{itemize}
\item Digit reductions and common complements: \texttt{SquareBatch75B}, \texttt{SquareBatch75B2}; the five smaller interfaces are discharged by \texttt{SquareBatch74A2}, \texttt{75A1}, \texttt{75A2}, \texttt{75A7}, \texttt{75A8}, with the direct weighted-family argument in \texttt{72B4} and its proved inputs.
\item Full comparison on both shores: \texttt{SquareBatch75B2}, specifically its\newline \texttt{bothFull75\_of\_binaryCommon} receiver and its common-complement consumer. The proof follows actual period and no-cross graph receivers; it does not depend on the stronger unused atlas of every periodic row.
\item The pure-free centre alternatives: the residue grid and binary comparator are handled by \texttt{SquareBatch76A2}, \texttt{77A1}, \texttt{77A2}, \texttt{77A3}, \texttt{78A5}. The peeled-centre local projection and mode inputs pass through \texttt{75B5}, \texttt{77B1}, \texttt{77B2}, \texttt{77B3} and the final three-square integration.
\item The last single-pair type: \texttt{SquareBatch79A1} establishes the nonfull even-count input from an actual additive table, \texttt{79A2} performs genuine odd spectator erasure, and \texttt{79B1}, \texttt{79B2}, \texttt{79B3} handle the full low-grid spectral supply and the two explicit packing endpoints. The final receiver \texttt{79C2.hPQ79} discharges the last named parameter of \texttt{78C2.cyclic\_spectral\_iff\_tiles78}.
\item The reverse uses \texttt{SquareBatch62C2.square\_reverse\_62}, which uses the CRT/digit proof of CM necessity and the canonical character construction, rather than postulating the reverse as an axiom.
\end{itemize}

The delivered build record for the final integration of \texttt{PaqBRC.lean} reports exit status zero, with the final module's \texttt{\#print axioms} output for the three top-level declarations (equivalence and each separate implication) listing only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The same log contains actual instantiations at \((2,3,5)\) and a reordered triple. These are not substitutes for the general theorem. The exact final source commitment and verification instructions accompany the code; any subsequent independent replay is distinct from the development's own build.

\subsection*{Scope and disclosure}
This paper establishes the three-square cyclic theorem, not the unrestricted three-prime arbitrary-exponent conjecture or its extension to all finite cyclic groups. The proof, formalization and manuscript were developed with substantial AI assistance under the author's direction. The computer-checked result reported here is the formal theorem above; it is not a claim of independent human verification of the manuscript or of peer review.